\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in,top=1.01in,bottom=1.01in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,newtxtext,newtxmath,microtype}
\usepackage{booktabs,fancyhdr,needspace,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\definecolor{deep}{HTML}{13304A}
\definecolor{sea}{HTML}{006864}
\definecolor{linkblue}{HTML}{184FAD}
\definecolor{rust}{HTML}{974423}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={The 1/3-2/3 conjecture for interval orders},
  pdfauthor={Mitchell Gracie},
  pdfsubject={The 1/3--2/3 conjecture for finite interval orders},
  pdfkeywords={interval orders, balanced pairs, linear extensions, order polytopes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\maj}{\mathrel{\triangleleft}}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\pr}[1]{\PP(#1)}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\gain}{\varphi}
\newcommand{\step}[1]{\par\smallskip\needspace{2.5\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\inc}{\parallel}
\AtBeginDocument{\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}%
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}}
\title{\vspace{-1.4em}\bfseries The $\boldsymbol{1/3}$--$\boldsymbol{2/3}$ conjecture for interval orders}
\author{Mitchell Gracie\\[2pt]
{\small Independent researcher}\\
{\small\href{mailto:mitch.gracie@gmail.com}{\texttt{mitch.gracie@gmail.com}}}}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}

\begin{abstract}
Every finite interval order other than a chain has two elements that
occur in each relative order in at least a third of its linear extensions.
In the majority order of a putative counterexample, call an
element a record if it maximizes the number of predecessors in its
prefix and the number of successors in its suffix. Between some
two successive records the difference of these counts increases
by less than twice their distance. We show that these elements must
form a cover and that at least two intervening elements can move
freely across it. A sharp inequality for five elements of an arbitrary
finite poset rules out three such elements. Counting insertions
excludes the case of two. The proof requires no computer search,
and the theorem has been fully formalized in Lean~4.
\end{abstract}
\smallskip
\noindent{\small\emph{2020 Mathematics Subject Classification.} Primary 06A07.
Secondary 05A05, 60C05.}\par
\noindent{\small\emph{Keywords.} Balanced pair, interval order, linear extension, order polytope.}

\section{The majority order}\label{sec:prelim}

Let $P$ be a finite poset with strict order $<_P$. A \emph{linear
extension}, or \emph{word}, lists its elements in an order respecting $<_P$. Choose
one uniformly, with probability $\PP$ and expectation $\E$. Write
$x<y$ if $x$ occurs before $y$ in this random list, and put
\[
                  p(x,y)=\mathbb{P}(x<y).
\]
A pair of distinct elements is \emph{balanced} if
$p(x,y)\in[1/3,2/3]$. Throughout, $[a,b]$ includes both endpoints.

The $1/3$--$2/3$ conjecture asks whether every finite nonchain has
a balanced pair. The question arose in sorting with partial
information~\cite{Kis,Fr,L}. Comparing such a pair eliminates at least a third of the possible
extensions whatever the outcome. The constant is sharp. A two-element
chain together with an isolated point has three extensions, one for
each position of the point.

An \emph{interval order} admits closed bounded real intervals $I_x$
with $x<_P y$ exactly when $\max I_x<\min I_y$~\cite{Fi}.

\begin{theorem}\label{thm:main}
Every finite interval order other than a chain has a balanced pair.
\end{theorem}

Theorem~\ref{thm:main} has been fully formalized in Lean~4, including a proof of
the Kahn--Saks inequality that it uses.

Brightwell proved the conjecture for semiorders, the interval orders
that admit intervals of equal length~\cite{B,Br}. For unequal lengths, one
interval can extend beyond both ends of another. The proof turns on
how many such containments can occur in succession.
Other cases include width two~\cite{L}, height two~\cite{TGF},
$N$-free orders in the sense of Zaguia~\cite{ZN}, orders whose
cover graph is a forest~\cite{Z}, and posets of skew Young
diagrams~\cite[Theorem~4.1]{OS}. See also the survey of Chan and
Pak~\cite[Theorem~13.2]{CP}.

The \emph{balance constant} of a nonchain is the maximum of
$\min\{p(x,y),p(y,x)\}$ over distinct $x,y$. General lower bounds
are due to Kahn and Saks~\cite{KS}, Brightwell, Felsner and
Trotter~\cite{BFT}, and Aires, Chan, Pak and Panova~\cite{ACPP}.

Recent preprints announce the conjecture for all finite posets and
thus give Theorem~\ref{thm:main} as a special case~\cite{A,ABCH,H}.
Bai and Chan~\cite[Theorem~1.2]{BC} give a conditional finite
reduction. For $0<\varepsilon\le1/100$, it suffices to prove a
lower bound of $1/3+\varepsilon$ for all posets of width at least
three and size at most a computable $N(\varepsilon)$. The preprint posted by
Heilman~\cite[Theorem~1]{H} reports a computer-assisted proof for
all finite posets and credits GPT Astra~6.3 with the proof and
Swee Hong Chan with suggesting the strategy. Aires, Bai, Chan and
Heilman~\cite[Theorem~1.2]{ABCH} report a Lean~4 verification of
a quantitative form of the stronger Brightwell--Sah conjecture,
assuming the Kahn--Saks inequality. Both that paper and
Aguilera~\cite{A} give the gap proposed by Sah~\cite[Conjecture~5.2]{Sah}
following a question of Brightwell~\cite{Br}. That is, the balance
constant exceeds $1/3$ by a uniform amount outside the ordinal
sums of singletons and copies of the three-element example.

Our aim is to explain how interval containment forces balance.
We use the Kahn--Saks inequality~\cite[Theorem~2.5]{KS}
and no general balance bound.
As in~\cite[Appendix~A]{H} and~\cite[Proposition~3.1 and Appendix~B]{ABCH},
we bound gaps in mean position. Here the key is
that in any suffix of an extension, an element with largest successor
set lies below every nonminimal element of the suffix.

\step{The majority word}
Suppose, towards a contradiction, that $P$ is a finite interval
order with an incomparable pair but no balanced pair. Write $x\maj y$ if
$p(x,y)>2/3$. Exactly one orientation holds for each distinct pair.
If $x\maj y\maj z$, then $p(x,z)\ge p(x,y)+p(y,z)-1>1/3$, forcing
$x\maj z$. Thus $\maj$ is a strict total order extending $P$.
This already explains the case of a nontrivial automorphism
\cite{GHP,OS}. Such an automorphism would preserve the probabilities,
hence the finite total order $\maj$, forcing it to be the identity.

Call the list in order $\maj$ the \emph{majority word} and its
elements \emph{letters}.
Predecessors and successors refer to $P$, and $x\inc y$ denotes
incomparability. For the strict downset, strict upset and their size difference write
\[
 D(x)=\{y:y<_P x\},\qquad U(x)=\{y:x<_P y\},\qquad
 \gain(x)=|D(x)|-|U(x)|.
\]
The $D(x)$ are nested by left endpoints and the $U(x)$ by decreasing
right endpoints. The intervals of an antichain have a common point
since the largest left endpoint is at most the smallest right endpoint.
Thus every predecessor of a member lies below every successor of a member.

For distinct letters we have the exchange rule~\cite[Lemma~7 in the preprint]{Z}
\begin{equation}\label{eq:ex}
 D(x)\subseteq D(y),\quad U(x)\supseteq U(y)
       \quad\Longrightarrow\quad x\maj y .
\end{equation}
Indeed, when $y<x$ we can swap them. All predecessors of $x$ precede
$y$ and all successors of $y$ follow $x$. This injection gives
$p(x,y)\ge1/2$, which suffices. Duality reverses the majority word
and negates $\gain$.

\step{Idea of the proof}
A \emph{record} maximizes $|D|$ in its prefix and $|U|$ in its suffix,
ties allowed. For $x$ in majority position $j$, the number of
later incomparable letters minus the number of earlier ones is
\begin{equation}\label{eq:imbalance}
  (|P|-j-|U(x)|)-(j-1-|D(x)|)=|P|+1-2j+\gain(x).
\end{equation}
The first and last letters involved in an incomparability are records.
The difference is positive at the first and negative at the last.
So between two successive records the increase in $\gain$ falls
short of two per step. Call this a \emph{drop}.

A letter that follows the left record but has fewer predecessors
must have lost successors by~\eqref{eq:ex}. Dually, a letter before
the right record with fewer successors must have gained predecessors.
We count the neighbours forced from each side. In a drop some letter is of both kinds.
Section~\ref{sec:records} shows that the records form a cover and
at least two intervening letters can be inserted anywhere between them.

For these letters to be separated from one another in majority,
their insertion windows must extend well beyond the shared interval.
But then they will often fall on the wrong side of a record.
Sections~\ref{sec:times} and~\ref{sec:finish} quantify this conflict.

\begin{lemma}[Chain obstruction]\label{lem:chain}
If $x\maj A$ and $D(A)\subseteq D(x)$, the set
$U(x)\setminus U(A)$ is not a chain.
\end{lemma}
\begin{proof}
We give the good-pair argument of Zaguia
\cite[Definition~1 and Theorem~2 in the preprint]{Z}. The hypotheses
imply $x\inc A$. Suppose the indicated set is a chain
$x_1<_P\cdots<_P x_k$, possibly empty, and put $x_0=x$.
If $x_j\maj A$, consider the extensions in which $x_j$ is the
last of these $k+1$ letters before $A$. All predecessors of $A$
precede $x_j$, and every successor of $x_j$ is either later in the
chain or above $A$. Swapping $x_j$ and $A$ therefore bounds the
probability of this event by $p(A,x_j)<1/3$.
Since $p(x_j,A)>2/3$, we must have $j<k$ and
$p(x_{j+1},A)>1/3$, hence $x_{j+1}\maj A$. Starting at $j=0$
gives a contradiction at $j=k$.
\end{proof}

It follows that under the inclusions in~\eqref{eq:ex},
$\gain(y)-\gain(x)\ge2$. If both inclusions are strict this is
immediate. If either is equality, apply Lemma~\ref{lem:chain}
or its dual.

\step{Uniform times}
Give the order polytope $\{t\in[0,1]^P:t_x\le t_y\text{ if }x<_P y\}$
normalized volume. Its extension simplices have equal
volume~\cite[Corollary~4.2 and \S5, (11)]{Stanley}, so sorting the times yields a uniform extension. Given the
word, the times are sorted independent uniform points, with equal
mean spacings including the two ends.

We use letters also for their times and $\ind{E}$ for the indicator
of an event $E$. On a \emph{slice} fixing some times, the remaining
ones have uniform volume on the feasible region, almost surely by
Fubini. On a specified slice probabilities and expectations are
conditional unless stated otherwise. The \emph{exterior} of a set of letters
consists of the times,
or in Appendix~\ref{app:run} the positions, of all other letters. Majority always refers to the
original law. If the free letters form an antichain their times are
independent, each uniform on its \emph{window} from the last predecessor
time (release) to the first successor time (deadline). Missing endpoints
mean $0,1$ respectively. We often rescale a fixed interval to $[0,1]$.

Weighting by a nonnegative increasing function can only increase
the mean of an increasing function. Indeed for independent copies
$X,X'$ the expectation of $(f(X)-f(X'))(g(X)-g(X'))$ equals twice
the covariance of $f(X),g(X)$. A decreasing weight reverses the inequality.
Here and below we use weights of positive mean. If a weight vanishes
on an entire slice, its integral inequality is automatic.

\begin{lemma}[A letter between two others]\label{lem:one}
If $x\maj A\maj z$, $D(A)\subseteq D(x)$ and
$U(A)\subseteq U(x)\cap U(z)$, then $|D(z)\setminus D(x)|\ge2$.
\end{lemma}
\begin{proof}
Suppose $|D(z)\setminus D(x)|\le1$. We have $D(A)\subseteq D(z)$, since otherwise
$D(z)\subsetneq D(A)$ by nesting and $z\maj A$ by~\eqref{eq:ex}. Also $A$ is incomparable with both letters.
Fix all times outside $x,A,z$, except that we also leave $g$
free in the last case below. In each case the window of $A$ is
fixed and contains $x,z$ by the inclusions. Scale it to $[0,1]$.
The time of $A$ is independently uniform there. We show
$\E z\le(1+\E x)/2$, giving $2p(A,z)\le1+p(A,x)$ on averaging. This is impossible
since the left side exceeds $4/3$ and the right side is below $4/3$.

If $x<_P z$, the only extra predecessor is $x$, so given $x$ and the
exterior of $x,A,z$, $z$ is uniform from $x$ to at most one, as $U(A)\subseteq U(z)$. If $D(z)\subseteq D(x)$,
then $x\inc z$ and, given $x$, the release of $z$ is at most $x$,
so the same mean bound follows.
It remains that $x\inc z$ and $D(z)=D(x)\cup\{g\}$ by nesting. Since $g\notin D(x)$ and $x\not<_P z$, we have $g\inc x$.
Also $g\inc A$ by $A\inc z$ and $D(A)\subseteq D(x)$.
We have $D(g)\subseteq D(z)\setminus\{g\}=D(x)$ and $U(g)\setminus\{z\}\supseteq U(x)$
by nesting since $g<_P z$ and $x\not<_P z$. If $x$ ranges over $[L,R]$, the release and
deadline of $g$ with $z$ removed are at most $L,R$ respectively. Coupling by a common
quantile gives $\E\max(L,g)\le(L+R)/2$. Restoring $z$ weights $g$
by the length available above $\max(L,g)$, nonincreasing in $g$. Thus the bound persists. Now
$z$ is released by $\max(L,g)$ and $x$ remains uniform on $[L,R]$, so $2\E z\le1+\E\max(L,g)\le1+\E x$.
\end{proof}

\section{Between successive records}\label{sec:records}

\subsection{Runs and the two estimates}

Take consecutive letters $x,A_1,\ldots,A_i$ of the majority word,
with $i\ge1$. They form a \emph{left run} if for every $j$ we have
$D(A_j)\subsetneq D(x)$ and $U(A_j)$ contains the upset of every
letter later than $A_j$ in majority. A run need not be maximal.
By~\eqref{eq:ex}, $U(A_j)\subsetneq U(x)$. Thus the interval of each
$A_j$ contains that of $x$. We call these $i$ letters the containers
and say the run has length $i$. Its lost successors, or \emph{losses}, are counted by
\[
             F_j=U(x)\setminus U(A_j),\qquad k_j=|F_j|.
\]
In particular $x\inc A_j$, and $A_j\inc A_l$ when $j<l$,
since $A_j<_P A_l$ would imply $A_j<_P x$. Every successor of $x$
therefore follows the run in majority. For $y\in F_j$ we have
$U(y)\subseteq U(A_j)$ by the run property. Consequently $F_j$
is an antichain, and so is $F_j\cup\{A_j\}$. The chain obstruction
gives $k_1\ge2$. In particular there is always a letter after the run.

\begin{proposition}[Run estimate]\label{prop:run}
In a left run, $k_1\ge2$, $k_2\ge5$ and $k_3\ge7$ whenever defined,
and $i\le3$. For the letter $z$ immediately following the run put
$t=|D(z)\setminus D(x)|$, $u=|U(A_i)\setminus U(z)|$. Then
\begin{equation}\label{eq:run}
                 k_i+t\ge2i+1,\qquad k_i+t+u\ge2i+2 .
\end{equation}
\end{proposition}

\begin{proposition}[Deletion and width]\label{prop:cut}
Let $e(P)$ be the number of linear extensions and write $P-i$
for the induced poset after deleting the element $i$. Put $q_i=e(P-i)/e(P)$.
In our counterexample we have
\[
  \textup{(1)}\quad q_i>1/18\ \text{for every }i,\qquad
  \textup{(2)}\quad\text{every antichain has size at most eight.}
\]
\end{proposition}

Appendix~\ref{app:run} derives Proposition~\ref{prop:run} from
Proposition~\ref{prop:cut} and the insertion comparisons.
Appendices~\ref{app:rank}--\ref{app:cut} prove the deletion and width bounds
using Section~\ref{sec:prelim} and the Kahn--Saks inequality.

\subsection{Finding and reading a drop}

\begin{lemma}\label{lem:drop}
There is a drop between two successive records.
\end{lemma}
\begin{proof}
Give a letter a \emph{left mark} if some earlier letter has a strictly
larger downset and a \emph{right mark} if some later one has a strictly
larger upset. Records are precisely the unmarked letters.
The first letter incident to an incomparability is a record.
Indeed every earlier letter is below it, so it has no left mark. If it has a right mark,
take $y$ with largest upset in the suffix starting there. Writing $u$
for that first letter, we have $D(u)\subsetneq D(y)$ by exchange.
Any $g\in D(y)\setminus D(u)$ has $U(g)\supsetneq U(y)$, since
$y\in U(g)$. Maximality of $U(y)$ in the suffix forces $g$ to
precede $u$, yet $g\notin D(u)$. This contradicts the choice of $u$.
Dually the last letter incident to an incomparability is a record.
By~\eqref{eq:imbalance} the difference in counts is positive at the
first such record and negative at the last. It must therefore decrease
between two successive records $x,y$ at distance $\delta$, giving
\begin{equation}\label{eq:drop}
                       \gain(y)-\gain(x)<2\delta .
\end{equation}
\end{proof}

Fix a drop~\eqref{eq:drop}. Each interior letter has at least one mark.

\step{Propagation of marks}
If a right-marked $A$ immediately precedes a left-marked $B$,
then $D(A)\subsetneq D(B)$. Otherwise $D(B)\subseteq D(A)$
and $U(B)\subsetneq U(A)$ by exchange. A witness $w$ for the
right mark of $A$ must follow $B$. Then
$U(B)\subsetneq U(A)\subsetneq U(w)$ and $D(B)\subseteq D(w)$
by exchange. The dual of Lemma~\ref{lem:one} applied to $w,B,A$
would give $|U(A)\setminus U(w)|\ge2$, a contradiction.
By duality $U(B)\subsetneq U(A)$ as well.
Now $w$ witnesses a right mark for $B$ as well. Any witness for
the left mark of $B$ precedes $A$ and marks $A$ too.

Once a right mark appears, it persists. Indeed the next interior
letter either has one already or has a left mark, so the argument
above applies. Dually left marks form a prefix. The interior therefore
consists of left marks alone, double marks, then right marks alone,
allowing empty blocks. In the first two blocks the running maximum
of downsets stays $D(x)$ and strictly contains each downset. Dually
$U(y)$ strictly contains all upsets in the last two. The outer blocks
are a left run and a reversed left run when nonempty.

There must be a double mark. For an empty interior use~\eqref{eq:ex}
and the gain of two. For a single run use the second bound of
\eqref{eq:run} with the opposite record as $z$. For two nonempty
adjacent runs of lengths $m,h$ excluding their records, let $A,B$
meet at their junction. Then $D(x)\subseteq D(B)\subseteq D(y)$
and $U(x)\supseteq U(A)\supseteq U(y)$. The first bound of
\eqref{eq:run} from each side gives
\[
 \gain(y)-\gain(x)=
 (|U(x)\setminus U(A)|+|D(B)\setminus D(x)|)
 +(|D(y)\setminus D(B)|+|U(A)\setminus U(y)|)
 \ge2(m+h+1),
\]
contrary to~\eqref{eq:drop}.

\subsection{Two failures at one letter}

We next give a local statement.
Suppose $o$ has both marks. Let $x$ be the last letter with largest
downset among the letters before $o$, and let $y$ be the first with
largest upset among those after $o$. Call a letter $C$ strictly
between $x$ and $y$ in majority \emph{common} if
\[
                D(C)\subseteq D(x),\qquad U(C)\subseteq U(y).
\]
In particular $o$ is common.

\begin{proposition}[Two failures at one letter]\label{prop:middle}
There are at most two common letters. They occur consecutively.
If there are two, $y$ covers $x$. In all cases, writing $\delta$
for the distance from $x$ to $y$ in majority,
\[
                  \gain(y)-\gain(x)\ge 2\delta .
\]
\end{proposition}

This will suffice. In a drop take a letter with both marks, as
found above. The running maximum of downsets stays at the left
record until this letter, with no further tie. The reverse statement
holds for upsets. Thus the $x,y$ selected here are exactly the two
records in~\eqref{eq:drop}. We prove the proposition without assuming
a drop.

\step{Reading the two sides}
From $x$ through $o$ the upsets decrease strictly. Indeed every
letter after $x$ in this segment has strictly smaller downset and
hence strictly smaller upset than $x$ by exchange. If two of them
$A\maj B$ satisfied $U(A)\subseteq U(B)$, then
Lemma~\ref{lem:one} at $x,A,B$ would give a predecessor of $B$
outside $D(x)$. Dually the downsets increase strictly from $o$
through $y$. In particular
$U(o)\subseteq U(x)\cap U(y)$ and $D(o)\subseteq D(x)\cap D(y)$.
Lemma~\ref{lem:one} at $x,o,y$ gives $|D(y)\setminus D(x)|\ge2$.
Its dual gives $|U(x)\setminus U(y)|\ge2$. Nesting now yields
$U(x)\supsetneq U(y)$ and $D(y)\supsetneq D(x)$. Thus $x,y$
are records, since $U(y)$ contains every upset after $o$ and
$D(x)$ contains every downset before $o$.

Since upsets decrease from $x$ to $o$, the letters there with upset
in $U(y)$ form a final stretch. Dually those after $o$ with downset in
$D(x)$ form an initial one. Thus the common letters form one block. Number them
in majority order and write the whole segment as
\begin{equation}\label{eq:word}
          x,\quad L_1,\ldots,L_m,\quad C_1,\ldots,C_s,\quad
                       R_h,\ldots,R_1,\quad y .
\end{equation}
When present the $L_i$ form a left run with $x$. Their upsets
strictly contain $U(y)$, which contains all upsets after $o$.
The $R_i$ give the dual run. Moreover
\begin{equation}\label{eq:common}
 D(C_1)\subsetneq\cdots\subsetneq D(C_s)\subseteq D(x),\qquad
 U(C_s)\subsetneq\cdots\subsetneq U(C_1)\subseteq U(y).
\end{equation}
Indeed the argument with Lemma~\ref{lem:one} applies to any two
common letters, and dually for their downsets. Each is incomparable
with both $x,y$ by the defining inclusions and majority order. The common letters form an antichain, since
$C_i<_P C_j$ would imply $C_i<_P x$.

Put $I=D(y)\setminus D(x)$, $J=U(x)\setminus U(y)$, $a=|I|$, $b=|J|$.
For $m>0$, use the first inequality of~\eqref{eq:run} with
$z=C_1$, so $t=0$. Since $U(L_m)$ strictly contains $U(y)$, at
least one more successor is lost on passing from $L_m$ to $y$. Thus
\begin{equation}\label{eq:left}
             |U(x)\setminus U(L_m)|\ge2m+1,\qquad b\ge2m+2 .
\end{equation}
For $m=0$ we already have $b\ge2$.
Dually $a\ge2h+2$. Thus
\[
       \gain(y)-\gain(x)=a+b\ge2(m+h+2),\qquad\delta=m+h+s+1 .
\]
This proves Proposition~\ref{prop:middle} when $s=1$.
Assume henceforth that $s\ge2$.

\step{The cover}
If $x\inc y$, fix the exterior of $x,A=C_1,B=C_s,y$ and scale
from the release of $B$ to the deadline of $A$, which come in this order since $A\inc B$. Their independent
windows are $[u,1]$ for $A$, $[0,v]$ for $B$, $u\le0$, $v\ge1$,
and two intersecting subintervals of $[0,1]$ for $x,y$.
Indeed every predecessor of either record is below every successor
of either, since their representing intervals meet. Thus the two
midpoints differ by at most $1/2$. Conditional on $A,B\in[0,1]$
they are independent uniforms there, and
$\E(\ind{x<A}+\ind{B<y})=1+\E(y-x)\le3/2$. Outside that event either
$A<0$ or $B>1$, so the sum is at most one. The reversal $B<A$
requires both letters to be inside and then has probability $1/2$.
Averaging over the exterior therefore gives
\[
  \tfrac43<p(x,A)+p(B,y)\le1+p(B,A)<\tfrac43 .
\]

Thus $x<_P y$. Put $S=P\setminus(D(x)\cup U(y))$. By the choice of $x,y$
and~\eqref{eq:word}, all letters through $C_s$ have their predecessors
in $D(x)$, and all letters from $C_1$ on have their successors in
$U(y)$. In $S$ the letters before the common block (\emph{rows})
are minimal, those after it (\emph{columns}) maximal, and the common
letters isolated. An element strictly between $x,y$ in $P$ would belong to $S$
and be neither minimal nor maximal there. Thus $x<_P y$ is a cover. The rows below $y$ are
precisely $I$, including $x$, and the columns above $x$ are $J$,
including $y$. Adjoin the common letters to each to get two antichains
(Figure~\ref{fig:blocks}). By Proposition~\ref{prop:cut}(2),
\begin{equation}\label{eq:list}
 \boxed{\quad s\ge2,\quad 2h+2\le a\le8-s,\quad
           2m+2\le b\le8-s.\quad}
\end{equation}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.03cm,y=.60cm,font=\small,line cap=round]
 \foreach \pos/\nam in {0/x,1/L_1,2/C_1,3/C_2,4/C_3,5/R_1,6/y}{
   \node at (\pos,0) {$\nam$};
   \ifnum\pos>0 \node[deep!65] at (\pos-.5,0) {$\maj$};\fi
 }
 \draw[sea,thick] (.7,.32)--(.7,.54)--(4.3,.54)--(4.3,.32);
 \draw[rust,thick] (1.7,-.32)--(1.7,-.54)--(5.3,-.54)--(5.3,-.32);
 \node[sea] at (2.5,1) {left marks};
 \node[rust] at (3.5,-1) {right marks};
 \foreach \y/\lab/\col in {1/I/sea,-1/J/rust}{
   \draw[\col,thick,rounded corners=4pt] (8,\y-.37) rectangle (10.8,\y+.37);
   \node[\col] at (9.4,\y) {$\lab$};
 }
 \node at (9.4,0) {$C_1\quad C_2\quad C_3$};
 \draw[deep] (7.72,1.45)--(7.55,1.45)--(7.55,-.3)--(7.72,-.3);
 \draw[deep] (11.08,-1.45)--(11.25,-1.45)--(11.25,.3)--(11.08,.3);
\end{tikzpicture}
\caption{A possible pattern of marks to exclude. Here all three common letters have both marks.
In general the outermost common letters may have just one mark each.
Each bracket on the right marks an antichain. Here $x\in I$ and $y\in J$.}
\label{fig:blocks}
\end{figure}

\section{The common interval}\label{sec:times}

Let $L$ be the release of $x$ and $H$ the deadline of $y$.
Then $L<x<y<H$ almost surely, and by~\eqref{eq:common} every
common window contains $[L,H]$ (Figure~\ref{fig:windows}). Put
\[
 \ell_i=\pr{C_i<L},\qquad r_i=\pr{C_i>H},\qquad
 \lambda=\ell_1+r_s,\qquad \tau=r_1+\ell_s .
\]
Fixing all times except the common letters, both window endpoints are nondecreasing
in $i$. Coupling by a common quantile shows that $\ell_i$ decreases
and $r_i$ increases, weakly, even conditionally. Thus $\lambda$
sums the larger tails and $\tau$ the smaller.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.06cm,y=.59cm,font=\small]
 \fill[sea!7] (3,-.2) rectangle (8,3.2);
 \foreach \x/\lab in {3/L,8/H}{
   \draw[dashed,deep!65] (\x,-.32)--(\x,3.32);
   \node[below] at (\x,-.32) {$\lab$};}
 \foreach \i/\y/\lft/\rgt in {1/2.7/0/8.85,2/1.5/1.35/9.8,3/.3/2.25/10.7}{
   \draw[rust,thick,|-] (\lft,\y)--(3,\y);
   \draw[sea,very thick] (3,\y)--(8,\y);
   \draw[rust,thick,-|] (8,\y)--(\rgt,\y);
   \node[anchor=east] at (-.35,\y) {$C_{\i}$};
 }
 \draw[deep,->] (3.25,3.83)--(7.75,3.83);
 \foreach \x/\lab in {4.22/x,6.78/y}{
   \fill[deep] (\x,3.83) circle (1.55pt);
   \node[above] at (\x,3.88) {$\lab$};}
\end{tikzpicture}
\caption{Three windows at fixed exterior times. Each tail probability
is the fraction of a window on that side of $[L,H]$.}
\label{fig:windows}
\end{figure}

\subsection{Distance from each end}

The next estimate holds in any finite poset for distinct
$x,y$ with $D(x)\subseteq D(y)$ and $U(y)\subseteq U(x)$.
Use $I,J,a,b,L,H$ as above, and put $S=P\setminus(D(x)\cup U(y))$.
Allow any family of distinct common letters $C_i$ different from
$x,y$, with $D(C_i)\subseteq D(x)$ and $U(C_i)\subseteq U(y)$.
The inclusions exclude $y<_P x$ but allow $x\inc y$.

\begin{lemma}[Mean distances from the ends]\label{lem:means}
Fix all times outside $S$. Scale $[L,H]$ to $[0,1]$ and write
$t=x$, $v=1-y$. On this slice
\[
              \E t\ge1/(b+2),\quad \E v\ge1/(a+2).
\]
\end{lemma}
\begin{proof}
Both $x,y$ lie between the fixed markers $L,H$. Each $C_i$ belongs
to $S$, since $C_i<_P x$ or $y<_P C_i$ would force $y<_P x$.
Its predecessors and successors all lie outside $S$. Thus the common
letters have independent uniform times, independent of the other
moving letters. Let $f(t)$ be the section volume at $x=t$.
For $t<t'<1$ send $x$ to $t'$ and each time $w\le1$ in $J$ to
$1-(1-w)(1-t')/(1-t)$. Every successor of $x$ below one belongs to $J$, and
every successor of a moving letter is itself a successor of $x$.
If $x\inc y$, then $y$ stays put and no moved letter lies below it in $P$.
Thus the change preserves feasibility. The moved subset of $J$ is
recoverable by the threshold one, so this injection of sections has
Jacobian
$((1-t')/(1-t))^j$ when $j\le b$ letters move with $x$.
Thus $f(t)/(1-t)^b$ is nondecreasing. The density proportional to
$(1-t)^b$ has mean $1/(b+2)$, proving the first inequality by
weighting. Duality gives the second.
\end{proof}

\subsection{How far can a window extend?}

For this bound we return to our interval order without a balanced pair.

\begin{lemma}[Letters beyond a deadline]\label{lem:outside}
If $B\maj y$, $D(B)\subseteq D(y)$ and $U(B)\subseteq U(y)$,
then $|U(y)\setminus U(B)|\le11$.
\end{lemma}
\begin{proof}
In $Q=U(y)\setminus U(B)$ there are at most seven maximal letters,
since they form an antichain together with $B$ and
Proposition~\ref{prop:cut}(2) applies. Every nonmaximal $w\in Q$ lies
below all of $U(B)$, since for $w<_P z\in Q$ and $u\in U(B)$,
$B\in D(u)\setminus D(z)$ implies $D(z)\subsetneq D(u)$.
Let $k$ count the nonmaximal letters of $Q$. In every word on
$P-B$, inserting $B$ just after $y$ or just after any one of these
$k$ letters is legal. Its predecessors are already before $y$ and
all its successors are still to come. These $k+1$ choices give
distinct extensions with $y$ before $B$, so
\[
               (k+1)/18<(k+1)q_B\le p(y,B)<1/3 .
\]
Thus $k\le4$.
\end{proof}

\subsection{The overlap of two windows}

In our application $A=C_1$ and $B=C_s$. Lemma~\ref{lem:outside}
and its dual give
\[
                   |D(x)\setminus D(A)|,\ |U(y)\setminus U(B)|\le11 .
\]
For the calculation itself take any finite poset satisfying these
two bounds with distinct $x,A,B,y$ and
\[
 D(A)\subseteq D(B)\subseteq D(x)\subseteq D(y),\qquad
 U(B)\subseteq U(A)\subseteq U(y)\subseteq U(x).
\]
Write $T=H-L$. With the times outside $A,B$ fixed, write the two
windows and their lengths as
\[
       [L-e,H+f],\quad [L-g,H+h'],\qquad
       M=T+e+f,\quad N=T+g+h' .
\]
Here $e\ge g\ge0$ and $h'\ge f\ge0$ by inclusion.
Write $V=T+g+f$ for the length of their intersection.
The two letters are independent uniform points on these windows.
As above let $\lambda$ sum the left tail of $A$ and right tail of
$B$, and $\tau$ the other two tails.
For $B<A$ both must be in the intersection. Thus
\[
  2p(B,A)=\E\frac{V^2}{MN},\qquad
  \lambda=\E\left(\frac eM+\frac{h'}N\right),\qquad
  \tau=\E\left(\frac fM+\frac gN\right).
\]
Write $\chi=V^2/(MN)$ for the overlap ratio on this slice.

\begin{lemma}[Separation]\label{lem:gap}
The two windows satisfy
\[
  1-\E\chi\le\lambda-\tfrac27\tau,\qquad
  1-\E\sqrt{\chi}\le\tfrac34\lambda-\tfrac18\tau .
\]
\end{lemma}

The first inequality will be used for two letters. The square root
in the second lets us compare three letters by multiplying two
overlap ratios. We give the common calculation first.

\step{Extending an endpoint}
Delete $A,B$ and write $\E_0$ for expectation on the uniform
polytope of the remaining poset. Restoring the two letters weights
this law by $MN$, so $\E F=\E_0[FMN]/\E_0[MN]$ for every bounded
function $F$ of the remaining times. Consider the following estimates on the right, and their
reflections on the left.
\begin{align}
 \E_0[Tf]&\ge\tfrac16\E_0[fh'],&
 \E_0[f^2]&\ge\tfrac16\E_0[fh'],\label{eq:mom}\\
 \E_0\left[\frac{h'M}{1+\sqrt{T/(T+h')}}\right]
   &\le\tfrac34\E_0[h'M],&
 \E_0\left[fN\sqrt{\frac{T}{T+h'}}\right]
   &\ge\tfrac14\E_0[fN].\label{eq:rootmom}
\end{align}

Put $Q=U(y)\setminus U(B)$, so $|Q|\le11$. In the erased polytope fix the times outside
$\{y\}\cup Q$. This fixes $L$, $e$, $g$ and the deadline $H_B=H+h'$
of $B$. Scale $[L,H_B]$ to $[0,1]$. Fix also the identities and
times of all members of $Q$ beyond one. If none remain then
$f=h'=0$ and the right-hand estimates are immediate. Otherwise let $n$ remain and specify the earliest one.
Its time $t$ satisfies $T=t$ and $h'=1-t$ in these coordinates.
All the estimates in~\eqref{eq:mom}--\eqref{eq:rootmom} are
homogeneous of degree two, so we
can return to the original scale before averaging.

\step{Varying the first time}
Write the other $n-1$ coordinates as $t+(1-t)u_i$.
Then $f=(1-t)w$, where $w$ is the least normalized coordinate of
a member of $U(A)\setminus U(B)$ still present. Count the earliest
coordinate as zero and take an empty minimum to be one.
Fix the $u_i$. Feasibility for the $n$ letters persists as $t$
increases. Their times increase in the original order. Their fixed
successors lie at or above one, either in $U(B)$ or in the part
of $Q$ already fixed. The release $r_0$
of $y$ is fixed and nonnegative since $D(x)\subseteq D(y)$.
Integrating $y$ contributes $(t-r_0)_+$, and the Jacobian is
$(1-t)^{n-1}$.

Weight by $fh'=w(1-t)^2$. Relative to $t(1-t)^{12}$ the resulting
density is nondecreasing, since $n\le11$ and $(t-r_0)_+/t$
is nondecreasing. Under the reference density proportional to
$t(1-t)^{12}$ the mean of $t/(1-t)$ is $1/6$ by integration
by parts. This gives the first bound of~\eqref{eq:mom}.

Write $h'M$ and $fN$ as $(1-t)C(t)$ with $C(t)=e+t+(1-t)w$
and $C(t)=w(g+1)$, respectively. Relative to $\rho(t)=t(1-t)^{11}$ the density ratio $R(t)$
is $(t-r_0)_+C(t)/(t(1-t)^{11-n})$ on feasible times and zero elsewhere.
It is nondecreasing since $w\in[0,1]$ and $n\le11$.

Put $\theta=\sqrt t$. The same function $\theta/(1+\theta)$ controls
both estimates in~\eqref{eq:rootmom}. To bound its mean from below, set
$\Psi(t)=t^2(1-t)^{12}/(1+\theta)^3$. For $0<t<1$ direct differentiation gives
\[
 8\rho(t)\left(\frac{\theta}{1+\theta}-\frac14\right)+\Psi'(t)
 =\frac{\rho(t)\theta(12\theta^2-5\theta+1)}{2(1+\theta)^3}\ge0 .
\]
Write $F(t)=\theta/(1+\theta)-1/4$. Since $\Psi(0)=\Psi(1)=0$,
$\int_0^1 F\rho\ge0$. Now $F$ changes sign from negative to positive
at $1/9$, so $F(t)(R(t)-R(1/9))\ge0$. Hence
$\int_0^1 F\rho R\ge R(1/9)\int_0^1 F\rho\ge0$. For $h'M$ use
$1/(1+\theta)=1-\theta/(1+\theta)$ and for $fN$ use
$\theta\ge\theta/(1+\theta)$. This proves~\eqref{eq:rootmom}.

\step{Varying the remaining times}
For the other bound of~\eqref{eq:mom} fix $t$ instead. If $w$ is
not identically zero, the ratio $\pr{w\ge z\mid t}/(1-z)^{n-1}$
is nondecreasing for $0\le z<1$. Indeed for $z<z'<1$ send every
$u_i$ to $1-(1-u_i)(1-z')/(1-z)$. This preserves the order and
lower bounds, and the Jacobian is $((1-z')/(1-z))^{n-1}$.
Comparing the tail integral with density proportional to $(1-z)^{n-1}$
now gives
\[
 \frac{\E[w^2\mid t]}{\E[w\mid t]}
 =2\,\frac{\int_0^1 z\,\pr{w\ge z\mid t}\,\dd z}
              {\int_0^1 \pr{w\ge z\mid t}\,\dd z}
 \ge\frac2{n+1}\ge\frac16 .
\]
Here the conditional law is on the erased polytope. Multiply by
$(1-t)^2\E[w\mid t]$ and average. This proves~\eqref{eq:mom}.

\begin{proof}[Proof of Lemma~\ref{lem:gap}]
For the first claim put $c=2/7$ and expand
\[
\begin{aligned}
 V^2-MN+eN+h'M-c(fN+gM)
  ={}& (1-c)Tf+f^2-cfh'+(1-c)Tg+g^2-ceg\\
     &+(1-2c)fg+eh' .
\end{aligned}
\]
The first three terms have nonnegative mean under $\E_0$ by
\eqref{eq:mom}, since $(2-c)/6=c$. The next three follow by
duality. Divide by $\E_0(MN)$ to obtain the claim.

For the second, $V\ge\sqrt{(T+f)(T+g)}+(f+g)/2$ by AM--GM.
Consequently
\[
 \sqrt{\chi}\ge \sqrt{1-e/M}\sqrt{1-h'/N}
                       +\frac{f+g}{2\sqrt{MN}} .
\]
For $u,v\in[0,1]$, $1-uv\le(1-u)+(1-v)$. The second factor costs
\[
 \E\big[1-\sqrt{1-h'/N}\big]
 \le \E\left[\frac{h'/N}{1+\sqrt{T/(T+h')}}\right]
 \le \tfrac34\E[h'/N]
\]
by~\eqref{eq:rootmom}, and the first factor has the dual bound.
For the positive term, $M/N\ge T/(T+h')$ since $M\ge T+g$.
Thus
\[
 \E\frac{f}{\sqrt{MN}}
 =\E\left[\frac fM\sqrt{\frac MN}\right]\ge\tfrac14\E[f/M]
\]
by the second part of~\eqref{eq:rootmom}. Apply the dual bound to
$g$ and combine the estimates.
\end{proof}

\needspace{12\baselineskip}
\subsection{A sharp inequality for five letters}

\begin{theorem}\label{thm:five}
Let $x,A,C,B,y$ be distinct elements of any finite poset with
\[
 \begin{aligned}
 D(A)&\subseteq D(C)\subseteq D(B)\subseteq D(x)\subseteq D(y),\\
 U(B)&\subseteq U(C)\subseteq U(A)\subseteq U(y)\subseteq U(x).
 \end{aligned}
\]
Suppose $|D(y)\setminus D(x)|, |U(x)\setminus U(y)|\le5$ and
$|D(x)\setminus D(A)|, |U(y)\setminus U(B)|\le11$. Then
\begin{equation}\label{eq:five}
 \boxed{7p(A,x)+8p(C,A)+8p(B,C)+7p(y,B)\ge10.}
\end{equation}
\end{theorem}

\begin{proof}
Fix all times other than those of $A,C,B$. The three times are independent
uniforms on their windows. If the middle window has length $W$
and overlaps the other two in lengths $u,v$, then $u+v=W+V$
and $u,v\le W$ by the order of the endpoints. Hence $uv\ge WV$.
The two conditional reversal probabilities have sum
\[
      \frac{u^2}{2MW}+\frac{v^2}{2WN}
             \ge\frac{uv}{W\sqrt{MN}}\ge\sqrt{\chi} .
\]
The outer windows do not depend on the time of $C$.
Averaging and applying Lemma~\ref{lem:gap} gives
\[
             8\big(p(C,A)+p(B,C)\big)\ge8-6\lambda+\tau .
\]
Now fix only the times outside $S$, leaving $x,y$ free as in
Lemma~\ref{lem:means}. Both mean distances from the ends in
the rescaled interval are at least $1/7$. The common letters are independent
of $x,y$ there. Counting the outside tails in full and the inside
parts with weight $1/7$, we get
\[
         7\big(p(A,x)+p(y,B)\big)\ge7\lambda+2-\lambda-\tau .
\]
Adding cancels both tails.
\end{proof}

\step{Sharpness}
Take a chain of six letters from $x$ to $y$ and three isolated
letters $A,C,B$. This is an interval order. Each isolated letter
has seven equally likely slots relative to the chain. The two
outer probabilities are $1/7$ and the middle two are $1/2$,
giving equality in~\eqref{eq:five}.

\step{Application to the common block}
Return to~\eqref{eq:word}. If $s\ge3$, take $A=C_1$, $B=C_s$
and any intermediate $C$. The inclusions follow from~\eqref{eq:common},
the bounds of five from~\eqref{eq:list} and those of eleven from
Lemma~\ref{lem:outside} and its dual. All four probabilities in
\eqref{eq:five} are below $1/3$, giving a sum less than
$(7+8+8+7)/3=10$. Thus $s=2$.

\section{The cost of two common letters}\label{sec:finish}

We have $A=C_1,B=C_2$. Write
\[
   \ell=\pr{A<L},\quad r=\pr{B>H},\quad
   d=\pr{B<L},\quad \epsilon=\pr{A>H}.
\]
The window endpoints give $d\le\ell$ and $\epsilon\le r$. Also
$\ell\le p(A,x)<1/3$ and $r\le p(y,B)<1/3$.
As $\E\chi=2p(B,A)<2/3$, the first estimate of Lemma~\ref{lem:gap} gives
\begin{equation}\label{eq:last}
           (\ell-2\epsilon/7)+(r-2d/7)>1/3 .
\end{equation}

To finish Proposition~\ref{prop:middle} we need $a+b\ge2(m+h+3)$. Otherwise~\eqref{eq:list} gives
\[
  \big(b-(2m+2)\big)+\big(a-(2h+2)\big)\le1,\qquad a,b\le6 .
\]
The two differences are nonnegative integers. At least one is zero.
We bound the two terms on the left of~\eqref{eq:last} by counting
the losses on their respective sides.

\step{An empty or tight end}
When $m=0$ we have $b\le3$. Lemma~\ref{lem:means} gives
\[
       \tfrac13>p(A,x)\ge\ell+\frac{1-\ell-\epsilon}{b+2}.
\]
Thus $\ell<1/6+\epsilon/4$, improved to $\ell<1/9+\epsilon/3$
when $b=2$.

Call the left end tight if $m>0$ and $b=2m+2$.
By~\eqref{eq:left} the last container $Y=L_m$ has just one more
successor than $y$. Thus $D(Y)\subsetneq D(A)$ by the dual of
Lemma~\ref{lem:one} at $y,A,Y$. Indeed the reverse inclusion
would give at least two such successors. The letters $Y,A$ are incomparable, since $Y<_P A$ would give
$Y<_P x$. Also $U(Y)\supseteq U(A)$. Fixing all other times fixes
$L$ and orders both window endpoints, so a common quantile gives
$\ell\le\pr{Y<L}$. For $m=1$ apply
Lemma~\ref{lem:three} to the three losses from $x$ to $Y$, taking
the first in majority as the distinguished loss.
For $m=2$ there are five losses and Lemma~\ref{lem:losses}
applies as at the end of Appendix~\ref{app:four}. Thus
\[
                \ell<1/7\quad(m=1),\qquad \ell<1/8\quad(m=2).
\]
In particular $\ell-2\epsilon/7<1/6$ at any empty or tight end,
and it is less than $1/7$ whenever $b=2m+2$, since $\epsilon<1/3$.
The dual assertions hold for $r-2d/7$.

\step{One extra successor}
By~\eqref{eq:last}, one end is nonempty and has an extra letter.
By duality take this to be the left end. Then $b=2m+3\le6$,
so $m=1$ and $b=5$. Write $O=L_1$, $k=|U(x)\setminus U(O)|$.
By~\eqref{eq:left}, $k=3$ or $4$. At the right end $a=2h+2$, so
$r-2d/7<1/7$. If $k=4$ then $|U(O)\setminus U(y)|=1$, so the same coupling
as at a tight end and Lemma~\ref{lem:three} give $\ell<2/11$, impossible since
$2/11+1/7<1/3$.

Suppose $k=3$. Write $B_1,B_2,B_3$ for the three losses in majority
order, $Z=\ind{B_2<B_1}+\ind{B_3<B_1}$ and put
\[
                    S_0=20\ind{O<x}+16\ind{A<O}+Z .
\]
We claim
\begin{equation}\label{eq:trunc}
                  \E S_0\ge12(1-\epsilon)+8\ell+5\epsilon .
\end{equation}
On $A<H$, the word is uniform with the additional relations
$A<_P u$ for every $u\in U(y)$. These relations introduce no
new comparisons among the other letters, since every predecessor
of $A$ already lies below $y$. The upset of $A$ is now $U(y)$.
Thus $x,O,A$ are an antichain to which the $(3,2)$ inequality of
Lemma~\ref{lem:losses} applies. Indeed $O\inc A$ as above, the three losses from $x$ to $O$
are unchanged, and the two further losses are $U(O)\setminus U(y)$.
Together they form the antichain $J$. The release $L$ of $x$ is unchanged, and $A<L$ implies $A<H$.
This accounts for the first two terms in~\eqref{eq:trunc}.

On $A>H$ fix the positions outside $x,O,B_1,B_2,B_3$. This fixes $A$ and every
member of $U(y)$, hence the event. The one-container count of Lemma~\ref{lem:three}
gives $20p(O,x)+2\E Z\ge6$ conditionally. Its rotation alone
gives $p(O,x)\ge1/5$, since each image has at most five preimages
(with the identity on $O<L$).
Averaging these two bounds gives $20p(O,x)+\E Z\ge5$ on the slice.
This proves~\eqref{eq:trunc}.

\begin{proof}[Conclusion of Proposition~\ref{prop:middle}]
Since $\E S_0<38/3$, we obtain $\ell<1/12+7\epsilon/8$.
If $h>0$ then $\epsilon\le r<1/7$, so the left side
of~\eqref{eq:last} is less than
\[
                1/12+(7/8-2/7)/7+1/7<1/3 .
\]
If $h=0$ then $a=2$, and
\[
  \epsilon\le r<1/9+d/3\le1/9+\ell/3
                   <1/9+1/36+7\epsilon/24 .
\]
Hence $\epsilon<10/51<1/5$. Since $d<1/3$, the left side
of~\eqref{eq:last} is now less than
\[
         1/12+(7/8-2/7)/5+1/9+(1/3-2/7)/3<1/3 .
\]
Both cases contradict~\eqref{eq:last}, proving the proposition.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Lemma~\ref{lem:drop} gives two successive records with a drop.
As shown in Section~\ref{sec:records}, a letter between them
has both marks and selects those same two records.
Proposition~\ref{prop:middle} precludes their drop.
\end{proof}

\appendix
\section{Insertion along a run}\label{app:run}

We prove Proposition~\ref{prop:run}. Along a left run the upsets
strictly decrease by Lemma~\ref{lem:one} at $x,A_j,A_{j+1}$.
Thus $2\le k_1<\cdots<k_i$ by the chain obstruction.
The antichain $F_i\cup\{A_i\}$ gives $k_i\le7$ by Proposition~\ref{prop:cut}(2).

If the run continues after two losses, the next container has
no extra predecessor. We exclude this first, then four losses at the
second container and six at the third. We work in extension
positions, writing $\pos(w)$ for the position of $w$. Fixing the exterior leaves equally likely
fillings of the \emph{open} positions. Releases and deadlines now
denote positions, with $0,|P|+1$ at missing ends. Events such as
$Y<L$ are unchanged by passing from times to positions.

\subsection{One container}\label{app:two}
A lost successor can force $x$ to be early, but it also competes
with other losses for the same places. We first count both effects in any finite poset.

\begin{lemma}[One container]\label{lem:three}
Let $x,Y$ be incomparable in a finite poset with
$D(Y)\subseteq D(x)$ and $U(Y)\subseteq U(x)$. Suppose the losses
$U(x)\setminus U(Y)=\{B_1,\ldots,B_k\}$ form a nonempty antichain.
Let $L$ be the release of $x$ and $Z=\sum_{j>1}\ind{B_j<B_1}$. Then, even conditional
on any feasible positions outside $x,Y,B_1,\ldots,B_k$,
\begin{equation}\label{eq:onecontainer}
  (k+1)(k+2)p(Y,x)+2\E Z
      \ge 2k+(k^2+k+2)\pr{Y<L}.
\end{equation}
Consequently, under the original law, if $p(Y,x)<1/3$ and
$p(B_j,B_1)<1/3$ for every $j>1$, then
\[
          \pr{Y<L}<\frac{k(k-1)}{3(k^2+k+2)} .
\]
In particular the bound is $1/7$ for three losses.
\end{lemma}
\begin{proof}
Fix the exterior positions. Send every filling to one with $Y$ before
$x$. Missing preimages
will tell us which losses are hard to interchange.
In words where $Y$ precedes
some member of $D(x)$, the score on the left of~\eqref{eq:onecontainer}
is at least $(k+1)(k+2)$. Set those words aside. In the remaining
family $\mathcal W$, of size $N$, both $x,Y$ follow all of $D(x)$.
Let $\mathcal V\subset\mathcal W$ consist of the $M$ words with $Y$
before $x$.

\step{Count the ways back}
Map $\mathcal W$ to $\mathcal V$ by bringing $Y$ to the earlier
of the two positions of $x,Y$. Leave words of $\mathcal V$ alone.
If $x$ comes first, use the following rule on the indicated positions,
leaving every other position unchanged.
\[
 \begin{array}{lll}
 \text{No loss before }Y & (x,Y)&\longmapsto (Y,x),\\
 B_i\text{ first among the losses, before }Y
                       &(x,B_i,Y)&\longmapsto (Y,x,B_i).
 \end{array}
\]
In either case $x$ still precedes all its successors. Moving $B_i$
later is legal because $U(B_i)\subseteq U(Y)$ by the antichain
hypothesis. Moving $Y$ earlier is legal because $D(Y)\subseteq D(x)$.
The inverse rotation sends $(Y,x,B_i)$ to $(x,B_i,Y)$. It makes
$B_i$ the first loss, since all other losses followed $x$.

In a word of $\mathcal V$ call $B_i$ available if all its predecessors
other than $x$ precede $x$ and $B_i$ precedes every member of $U(Y)$.
These are exactly the conditions for reversing the rotation with
$B_i$. The identity and the swap are always reversible. Thus if
$M_i$ counts words of $\mathcal V$ with $B_i$ unavailable, then
\[
                      N=(k+2)M-\sum_i M_i .
\]

\step{Count the failed swaps}
For $j>1$ let $Z_j$ count words of $\mathcal W$ with $B_j$ before
$B_1$. In the opposite orientation swap the two whenever all
predecessors of $B_j$ precede $B_1$ and $B_j$ precedes all of
$U(Y)$. This injects the swappable words into the $Z_j$ words.
The first map sends every exception to a word of $\mathcal V$ where $B_j$ is
unavailable. Indeed the new position of $x$ is at most the old
position of $B_1$, and $B_j$ stays put. Any predecessor of $B_j$
that was after $B_1$ stays after the new $x$, and any member of
$U(Y)$ before $B_j$ stays there too.

Each such image has at most $k+1$ preimages, since the rotation
with $B_j$ cannot be reversed. Hence $N-2Z_j\le(k+1)M_j$.
Summing over $j>1$ and using the count above gives
\[
      (k-1)N-2\sum_{j>1}Z_j\le(k+1)\big((k+2)M-N\big).
\]
This gives $(k+1)(k+2)M+2\sum_{j>1} Z_j\ge2kN$.
Each word set aside contributed at least $(k+1)(k+2)-2k=k^2+k+2$
above $2k$, proving~\eqref{eq:onecontainer}. Bound every comparison
on the left by $1/3$ for the last assertion.

All moves preserve exterior positions. The rotation alone also
preserves the identities and positions of losses after the deadline
of $Y$. If exactly $j$ losses precede that deadline, each image has
at most $j+2$ preimages. Under the original law, equality
in~\eqref{eq:onecontainer} holds when the only relations
are $x<_P B_i$. Then $p(Y,x)=1/(k+2)$ and the losses are exchangeable.
\end{proof}

\subsection{What two losses force}\label{app:twoforce}

\begin{lemma}\label{lem:twoforce}
If $k_1=2$, the letter $z$ immediately after $A=A_1$ has a
predecessor outside $D(x)$.
\end{lemma}
\begin{proof}
Suppose $D(z)\subseteq D(x)$. Then $x,A,z$ form an antichain, since
$A<_P z$ would imply $A<_P x$. We have $U(z)\subseteq U(A)$.
Write $F_1=\{y,v\}$ with $y\maj v$. Both follow $z$ in majority
by consecutiveness and are incomparable with $A,z$.

\step{An exchange}
Write $L_y,H_y$ for the release and deadline of $y$ in the
extension and put
\[
                \xi=\ind{x<z<L_y}-\ind{H_y<z}.
\]
We claim $\E \xi\ge0$. Indeed, if $U(y)\subseteq U(z)$
the negative indicator vanishes. Otherwise $U(z)\subseteq U(y)$.
In words with $z$ before $y$ and all predecessors of $y$ before $z$,
interchange $z,y$. This is a bijection onto words with $y$ before
$z$ and all successors of $y$ after $z$, since $D(z)\subsetneq D(y)$.
To see the resulting identity, split the event $x<z$ into the
positive event in $\xi$, the domain of this swap and the event $y<z$.
The image of the swap consists of all words with $y<z$ except for
the negative event in $\xi$. Consequently
$\E \xi=1-p(z,x)-2p(y,z)>0$ in this case.
The coefficients of the following score are chosen to offset the
two possible losses in the rotation count. Its expectation is
positive, since $A<x$, $z<A$ and $v<y$ each have probability below $1/3$.
\[
                 C=3-6\ind{A<x}-2\ind{z<A}-\ind{v<y}+\tfrac32 \xi .
\]
We show by counting that its mean is nonpositive.

Fix the positions outside $x,A,z,y,v$. Write $L$ for the position
of the last predecessor of $x$ and $H$ for that of the first
successor of $A$. Both are fixed. Call positions strictly between
$L,H$ \emph{inside}, and those after $H$ \emph{late}. The letter
$x$ must be inside, and the losses follow $x$. All predecessors of
$y,v$ precede $H$. Indeed, for any $u\in U(A)$, the letter $A$ is
in $D(u)$ and in neither $D(y)$ nor $D(v)$, so both downsets are
contained in $D(u)$. Moreover $U(y),U(v)\subseteq U(A)$.
Thus $A,z$ may both use any inside position, since their predecessors
lie in $D(x)$ and $U(z)\subseteq U(A)$.

If $A$ precedes $L$ then $C\le3-6+3/2<0$. Henceforth $A$ is inside.
For the following estimates fix which of $y,v$ are inside and
the positions of the late ones.
These extra choices are for estimating each family separately. We
will also pair words from different families.
If $j$ losses are inside, the one-container rotation on $x,A$ gives
$p(A,x)\ge1/(j+2)$, even with $z$ fixed. Indeed the rotation of Lemma~\ref{lem:three}
leaves $z$ in place and can use only the inside losses, so each image
has at most $j+2$ preimages. This deals with $z$ before $L$,
when $\ind{z<A}=1$ and $\xi\le0$.

\step{Move a late $z$ inside}
Suppose $z$ is late and fix its position. All predecessors of $y$
are before $H$ and all its successors are exterior, so $\xi$ is fixed.
If a successor of $y$ precedes $z$, then $\xi=-1$
and the bound $p(A,x)\ge1/4$ suffices. Otherwise $\xi=0$. If $y$ is
also late, either $v$ is inside, giving $\ind{v<y}=1$ and $p(A,x)\ge1/3$,
or both losses are late, giving $p(A,x)\ge1/2$.

There remains a late $z$ with $y$ inside and all successors of $y$
after $z$. On this family $C$ has mean at most $3/2$ since
$p(A,x)\ge1/4$. Interchange $y,z$. The earlier position is legal
for $z$ and the later one for $y$. Let $\mathcal L$ consist of these remaining late words
and $\mathcal I$ of words with $z$ inside, $y$ late and all
predecessors of $y$ before $z$. The swap injects $\mathcal L$
into $\mathcal I$. With only the original exterior positions fixed,
\[
  \sum_{\omega\in\mathcal L} C(\omega)
       \le \tfrac32|\mathcal L|\le\tfrac32|\mathcal I| .
\]
We may therefore discard $\mathcal L$ and add $3/2$ to the score
of every word in $\mathcal I$. This bounds the total across
families, since the swap changes which losses are late. It leaves $A$ in place,
so we may keep $A$ inside throughout. Then every word of $\mathcal I$ has $A,z$
inside and belongs to no family treated so far.

\step{A late loss}
Now $z$ is inside. Within each family given by the late losses and
their positions, $A,z$ are interchangeable, so
$p(z,A)=1/2$ and $p(A,x)=p(z,x)=a$.
If $y$ is late, then $\xi$ plus the indicator for a possible charge
is at most $\ind{x<z}$. Thus the mean score including charges is at most
\[
               2-6a-p(v,y)+\tfrac32(1-a).
\]
This is nonpositive whether $v$ is inside ($a\ge1/3$, $\ind{v<y}=1$)
or late ($a\ge1/2$).

\step{The first loss is inside}
Suppose $y$ is inside. In the average over this family we may
replace $\ind{A<x}$ by $\ind{z<x}$ and $2\ind{z<A}$ by one, by the symmetry just
proved. Make these replacements \emph{before} fixing the position
of $A$. With $A$ now fixed, let $a=p(z,x)$ in this smaller family.
Let $\eta_y$ be the probability of $z<x$ with some predecessor of $y$
after $x$, and define $\eta_v$ likewise. It suffices to prove
\[
                    6a+p(v,y)\ge2+\tfrac32\E \xi .
\]
Apply the rotation to $x,z$ on the inside positions only. Every other
successor of $x$ is a late loss or a successor of $A$, so it lies at or
beyond $H$ and does not obstruct the rotation.
Thus an inside loss is unavailable
at $x$ exactly when one of its exterior predecessors comes after $x$.
In the positive event of $\xi$, if $v$ is after $z$, then both
losses follow $z$. Swap $x,z$ to obtain a word counted by $\eta_y$.
Conversely, in a word counted by $\eta_y$ both losses follow $x$, so
the reverse swap is legal and puts $v$ after the new $z$. The
obstructing predecessor is exterior and stays in place. The
negative event of $\xi$ is impossible here, since $z$ is inside.
If $v$ is late this proves $\E \xi=\eta_y$. The rotation on $x,z$
with the one inside loss gives $3a=1+\eta_y$, which suffices.

Suppose both losses are inside. If no word in this family has
$x,v,z$ in this order with some predecessor of $y$ after $z$,
then again $\E \xi=\eta_y$. The rotation and failed swaps with $y,v$
give
\[
              4a=1+\eta_y+\eta_v,\qquad 1-2p(v,y)\le3\eta_v .
\]
These imply the desired inequality. Otherwise the four open
positions admit the order $x,v,z,y$ with a predecessor of $y$
after the third position. Hence $y$ is forced into the last
position, and $v$ can use the second. The only constraint on the
first three positions is that $x$ precede $v$, since $z$ is free
inside and $v$ can use either the second or the third. The fillings of
the four positions are $zxvy,xzvy,xvzy$. Thus $a=1/3$,
$p(v,y)=1$ and $\E \xi=2/3$, giving equality. The score, including
all charges, has nonpositive mean, a contradiction.
\end{proof}

This proves $k_1+t\ge3$ for a run with one container.
In particular $k_1\ge3$ if the run continues.

\subsection{Two containers}\label{app:four}
Call the first two containers $O,Y$. A loss at $O$ needs only $x$
before it among these three letters. A new loss at $Y$ needs both
$x$ and $O$. We use this difference to exchange losses between the
two groups.

\begin{lemma}[Two containers]\label{lem:losses}
Let $x,O,Y$ be an antichain in a finite poset, with
$D(O),D(Y)\subseteq D(x)$ and $U(Y)\subseteq U(O)\subseteq U(x)$.
Suppose the losses $U(x)\setminus U(Y)$ form an antichain. Write
\[
  U(x)\setminus U(O)=\{B_1,\ldots,B_k\},\qquad
  U(O)\setminus U(Y)=\{C_1,\ldots,C_d\}.
\]
Let $Z=\sum_{i>1}\ind{B_i<B_1}$, with any choice of $B_1$ in the
first group, and let $L$ be the position of the last predecessor of
$x$. The following inequalities hold.
\begin{align*}
 (k,d)=(3,1)&\quad\Longrightarrow\quad
       15p(O,x)+28p(Y,O)+\E Z\ge15,\\
 (k,d)=(4,1)\text{ or }(3,2)&\quad\Longrightarrow\quad
       20p(O,x)+16p(Y,O)+\E Z\ge12+8\pr{Y<L}.
\end{align*}
They hold also conditional on any feasible placement of all letters
outside $x,O,Y$ and the losses.
\end{lemma}

\begin{proof}
Call the letters other than $x,O,Y$ and the losses exterior. Fix
their positions and use the uniform law on the remaining fillings.
Write $H$ for the deadline of $Y$.
Each loss has all its successors in $U(Y)$, by the antichain
hypothesis. A loss is \emph{available at} a position if its exterior
predecessors precede that position and the loss itself precedes $H$.

\step{Before the common interval}
If $O$ precedes $L$, its comparison with $x$ suffices, since even
the larger right side in the five-loss case is at most $20$.
If $Y$ alone precedes $L$, then $\ind{Y<O}=1$, which resolves the
four-loss case. For five losses we need $20p(O,x)+\E Z\ge4$
on this event. The one-container count for $x,O$ gives
\[
 p(O,x)\ge1/(k+2),\qquad
 (k+1)(k+2)p(O,x)+2\E Z\ge2k .
\]
Indeed the rotations leave the early $Y$ in place, and the $C_j$
are successors of both $x$ and $O$. For $k=3$ use the first
inequality. For $k=4$ the second gives $15p(O,x)+\E Z\ge4$.

\step{Inside the common interval}
Restrict to words in which $x,O,Y$ all lie between $L$ and $H$.
Use probabilities on this family and write
\[
       a=p(O,x),\qquad b=p(Y,O),\qquad z=\E Z,\qquad
       m=\pr{Y<O<x}.
\]
We will count two kinds of unavailable losses. Put
\[
 \Delta=\sum_i\pr{O<x,\ B_i\text{ unavailable at }x},\qquad
 \Theta=\sum_j\pr{x<O,\ Y<O,\ C_j\text{ unavailable at }O}.
\]
The $B_i$ require $x$ alone among the three letters. The $C_j$
require both $x$ and $O$. We claim
\begin{align}
 (k+1)\Delta+2z&\ge k-1,\label{rot:swaps}\\
 (d+2)b&=1+dm+\Theta,\qquad (k+d+3)m\ge a,\label{rot:outer}\\
 (k+2d+2)a&\ge d+1+\Delta-\tfrac{k+2}{3}\Theta .\label{rot:inner}
\end{align}
Only the first line needs $B_1$. We prove the last two even for
$0\le k\le4$, $d\ge0$. Unavailability at $O$ enters two counts.
One count requires a $B_i$ before $O$, the other requires $Y$
before $O$. We will compare them by moving $Y$.

\step{Two direct counts}
For~\eqref{rot:swaps} use the failed swaps in the one-container
proof on $x,O$. Test a swap of $B_1$ before $B_i$ by requiring
the predecessors of $B_i$ to precede $B_1$ and $B_i$ to precede $H$.
This suffices since $U(B_1)\subseteq U(Y)$. As before each exception
maps to a word with $O$ before $x$ and $B_i$ unavailable at $x$.
The inverse using $B_i$ would require that it precede $H$ and
all the $C_j$ and that its exterior predecessors precede $x$.
So there are at most $k+1$ preimages, giving~\eqref{rot:swaps}.

Rotate $O,Y$ with the $d$ losses $C_j$. Both letters follow $L$,
so both are past all their predecessors. Each image with $Y$ before
$O$ has two automatic preimages. The inverse moves $C_j$ to the old
position of $O$, which works exactly when $x$ precedes $O$ and $C_j$
is available there. Thus $1=2b+d(b-m)-\Theta$.
Also the orders $Y,O,x$ and $O,Y,x$
have equal probability $m$ by swapping $O,Y$. Words in order
$O,x,Y$ map to order $O,Y,x$ by rotating $x,Y$ with their first loss,
or just swapping them. This gives at most $k+d+1$ further preimages
per word, proving~\eqref{rot:outer}.

\step{One rotation, then one exchange}
For~\eqref{rot:inner}, rotate $x,O$. The identity and plain swap
account for mass $2a$. In each remaining source word $x$ precedes
$O$ and the first $B_i$ precedes $O$. Rotate
\[
                         (x,B_i,O)\longmapsto(O,x,B_i).
\]
In the image $B_i$ is available at $x$ and precedes all the $C_j$.
Keep the index $i$ marked. We seek $d+1$ marked images
from each such source. Keep the rotated word and also try exchanging
$B_i$ with each $C_j$. Make the exchange precisely when $C_j$
was available at $O$ in the source, recording a failure otherwise.
Indeed $C_j$ now goes to the old position of $O$, after the new
$x,O$, and $B_i$ moves later but stays before $H$. On the four positions this gives
\[
      (x,B_i,O,C_j)\longmapsto(O,x,B_i,C_j)
                          \longmapsto(O,x,C_j,B_i).
\]

All successful outputs are distinct as marked words. The earliest
of $B_i,C_1,\ldots,C_d$ identifies the exchange, and we can undo it
and the rotation. In every output $B_i$ is still available at $x$.
The total mass of possible marked words is therefore at most $ka-\Delta$.
Writing $E$ for the mass of failed attempts, counted with multiplicity,
we have
\[
                  (d+1)(1-2a)\le ka-\Delta+E .
\]

\step{Why the same obstruction helps at the other end}
For each $C_j$ fix all positions except those of $x,Y,B_1,\ldots,B_k$.
Restrict to $x$ before $O$ with $C_j$ unavailable at $O$.
A filling contributes one to $E$ for this $C_j$ exactly when
some $B_i$ precedes $O$, and one to $\Theta$ exactly when $Y$ precedes $O$.
All exterior predecessors of the $C_j$ and the positions of
the $C_j$ themselves are fixed, so the unavailability condition
is constant on this family. Of the $k+2$ open positions let $r$
precede $O$. If $r=1$, only $x$ can precede $O$ among them, so
there is no failure. For $r\ge2$, the counts of fillings with $Y$
in successive open positions are nonincreasing. Moving $Y$ one open
position earlier is injective. A displaced $B_i$ moves later but
stays before $H$. If $x$ is displaced it moves to the second open
position, still before $O$ and all losses. Thus $Y$ precedes $O$
with probability at least $r/(k+2)$, by comparing the mean of
the first $r$ counts with the mean of them all.
Write $\alpha$ for the fraction with $Y$ before $O$. For $r\ge3$,
the ratio of the contribution to $E$ to that to $\Theta$ is at most
$1/\alpha\le(k+2)/3$. For $r=2$ the two events are complementary, since
only one open position besides that of $x$ precedes $O$. The ratio
is $(1-\alpha)/\alpha\le k/2\le(k+2)/3$. This last step is where we use $k\le4$. Summing over the slices and the
choices of $C_j$ gives $E\le(k+2)\Theta/3$.
This proves~\eqref{rot:inner}.

\step{Putting the counts together}
The coefficients come from the case with no exterior constraints.
There all exchanges succeed, $\Delta=\Theta=0$, $z=(k-1)/2$ and the last two
bounds are equalities. Indeed each marked word can be reversed
using the earliest of $B_i,C_1,\ldots,C_d$, and every word with
$O<Y<x$ has all $k+d+1$ preimages with $O<x<Y$.
We choose coefficients to give equality
in that case and to absorb the possible deficit in $z$ when some
losses are unavailable. For instance, for five losses the reference
triples $(a,b,z)$ are $(1/4,11/32,3/2)$ and $(1/3,13/48,1)$.
Equating the values of $ua+vb+z$ gives $8u-7v=48$, suggesting
$(u,v)=(20,16)$.
For clarity, for either score $ua+vb$ put
$c_1=u+vd/((d+2)(k+d+3))$. Then~\eqref{rot:outer} gives
\[
 ua+vb\ge c_1 a+\frac{v}{d+2}(1+\Theta)
 \ge\frac{c_1}{k+2d+2}\left(d+1+\Delta-\frac{k+2}3 \Theta\right)
       +\frac{v}{d+2}(1+\Theta)
\]
by~\eqref{rot:inner}. The three substitutions give
\[
\begin{array}{ccl}
 (k,d)&\text{Score}&\text{Lower bound}\\ \midrule
 (3,1)&15a+28b&14+\tfrac73\Delta+\tfrac{49}9\Theta\\
 (4,1)&20a+16b&\tfrac{21}2+\tfrac{31}{12}\Delta+\tfrac16\Theta\\
 (3,2)&20a+16b&11+\tfrac73\Delta+\tfrac19\Theta .
\end{array}
\]
In every row the coefficient of $\Delta$ is at least $(k+1)/2$.
Thus adding $z$ gains at least $(k-1)/2$ over the constant term
by~\eqref{rot:swaps}. This proves both assertions.
\end{proof}

\step{Application to a run}
Apply Lemma~\ref{lem:losses} to the first two containers $O,Y$
when $k_2\le5$. Then $k=k_1\ge3$ by Lemma~\ref{lem:twoforce},
and $d=k_2-k_1\ge1$. Choose $B_1$ first among the $B_i$ in
majority. Every comparison on the left has probability below $1/3$.
Four losses would give a score below $(15+28+2)/3=15$.
Thus $k_2\ge5$. For five losses the same comparison yields
\[
 \pr{Y<L}<\frac{(20+16+k-1)/3-12}{8}=\frac{k-1}{24}\le\frac18 .
\]
This is also the estimate used in Section~\ref{sec:finish}.

\subsection{Six successors}\label{app:six}
Suppose $k_3=6$, so $k_2=5$. Write $O,Y,W$ for the first three
containers, and let $R$ be the sixth loss, the unique member of
$F_3\setminus F_2$. It requires $x,O,Y$ but not $W$. We will show
\[
                         p(O,x)+p(Y,O)+p(W,Y)\ge1 .
\]
Fix the positions outside these ten letters (the four run letters
and six losses). Let $L$ be the release of $x$ and $H$ the deadline of $W$. If any container is
before $L$, at least one of the three comparisons holds. Restrict to
the remaining words.

\step{Cut at the sixth loss}
Put $S=\min(\pos(R),H)$, where $\pos(R)$ is the position of $R$. Split the first five losses
into the $B_i,C_j$ of Lemma~\ref{lem:losses}. Condition on which
of these five precede $S$, say $k$ of the first kind and $d$ of the
second, with $n=k+d$. Here $0\le k\le4$ and $0\le d\le2$.
We use two estimates on this same family of words.

First fix also the positions of $R,W$ and the losses after $S$.
The letters $x,O,Y$ and the $n$ remaining losses lie between $L,S$,
since $R$ succeeds all three in $P$.
Every omitted loss is fixed beyond $S$. The other fixed successors
of the moving letters are at or beyond $S$, so only the $n$ retained
losses impose successor constraints inside the interval. Their
exterior predecessor restrictions are unchanged. The counts
\eqref{rot:outer}--\eqref{rot:inner} therefore apply with deadline
$S$, including empty groups. Dropping the nonnegative $\Delta,m$ terms
gives
\[
 p(O,x)+p(Y,O)\ \ge\
   \frac{d+1}{k+2d+2}+\frac1{d+2}.
\]
Indeed the coefficient of $\Theta$ is nonnegative since
$3(k+2d+2)-(k+2)(d+2)=k(1-d)+4d+2\ge0$.
This bound survives averaging over the additional fixed positions
since $k,d$ depend only on the specified set.

\step{Insert the last container}
Return to the family with only the exterior positions and the set
of $n$ losses fixed. On $W<S$, swapping $W,Y$ is a bijection
between their two orders. Both follow $L$, and the only successor
of $Y$ outside $U(W)$ is $R$. Since $Y<S$, we have
$2p(W,Y)=\pr{W<S}$. The event $W<S$ is exactly that $W$ is in
one of the first $n+4$ of the ten open positions. To see this,
count only among those ten positions. If $S=\pos(R)$, exactly $n+3$
letters other than $W$ precede $R$. If $S=H$, the $n+4$ letters
before $H$ are $x,O,Y,W$ and the specified losses.

The counts of fillings with $W$ in successive positions are
nonincreasing. Move $W$ one position earlier among the ten,
interchanging it with the displaced letter. This is an injection,
since $W$ is free from $L$ to $H$ and the displaced letter moves
later while staying before $H$. All ten letters follow $L$ and
all their exterior successors belong to $U(W)$. The other nine keep their relative
order, and no letter crosses $H$, so the specified set stays fixed.
Consequently $p(W,Y)\ge(n+4)/20$.

\step{Adding the two bounds}
Since $n+4=(k+2d+2)+(2-d)$, the sum of the three probabilities
is at least
\[
 \frac{d+1}{k+2d+2}+\frac{k+2d+2}{20}+\frac1{d+2}+\frac{2-d}{20}
 \ \ge\ \sqrt{\frac{d+1}{5}}+\frac1{d+2}+\frac{2-d}{20}>1 .
\]
Here we used AM--GM. For $d=0,1,2$ the square root exceeds $2/5,37/60,3/4$ respectively.
This proves the required reversal bound after averaging.

\step{End of the proof of Proposition~\ref{prop:run}}
The three comparisons on the left have probabilities strictly below
$1/3$, so $k_3=6$ is impossible. Hence $k_3\ge7$, and strict
increase together with $k_i\le7$ precludes a fourth container.
We have proved $k_i+t\ge2i+1$ and $k_i\ge2i$ in all three cases.
If $u>0$ the second inequality in~\eqref{eq:run} follows. Otherwise
$U(z)=U(A_i)$ and Lemma~\ref{lem:one} at $x,A_i,z$ gives $t\ge2$.
\hfill$\square$

\needspace{10\baselineskip}
\section{Mean positions and deletion ratios}\label{app:rank}

We now prove the estimates for Proposition~\ref{prop:cut}, using
only Section~\ref{sec:prelim} and the Kahn--Saks inequality.
A small deletion ratio means many possible insertion slots. We
show how this forces a large gap in mean position.

\subsection{What deletion measures}
Index the majority word by $1,\ldots,n$, where $n=|P|$. We identify
letters with their indices in arithmetic expressions. Write $\pos(i)$
for the random position of $i$ in a uniform extension and $h_i=\E\pos(i)$.
Use markers at $\pos(0)=0$, $\pos(n+1)=n+1$. Here $[a,b]$ denotes all majority indices from $a$ through $b$.

Let $A_i,B_i$ be the positions of the last predecessor and first
successor of $i$, using markers at missing ends. Put
$\rho_i=\E(B_i-A_i)/2$, $T_i=1/q_i$. In a uniform word on $P-i$ let
$N_i$ count the slots for $i$ (gaps between letters or at either end).
Counting restorations gives $\E_{P-i}N_i=T_i$. Deletion from a uniform
word on $P$ weights this law by $N_i/T_i$. On restoration
$B_i-A_i=N_i+1$ and the mean position is the midpoint, so
\begin{equation}\label{ap:mid}
 h_i-\rho_i=\E A_i,\qquad h_i+\rho_i=\E B_i,\qquad
 \rho_i=\frac{\E_{P-i}[N_i(N_i+1)]}{2T_i}.
\end{equation}

One argument controls second moments of both slot counts and their overlaps.

\begin{lemma}[Two markers]\label{ap:lc}
Let $L,R$ be subsets of a finite poset of size $d$ with every
member of $L$ below every member of $R$. In a uniform extension
let $N$ be the distance from the last member of $L$ to the first
member of $R$, using positions $0,d+1$ at missing ends.
Then $t_j=\E(N-j)_+$ is log-concave for integers $j\ge0$, where
$z_+=\max(z,0)$. For any integer $h\ge0$ with $N>h$ surely, put
$\mu=\E N-h$. Then
\begin{equation}\label{ap:tails}
 t_{j+1}\le(1-1/\mu)t_j\quad(j\ge h),\qquad
 \tfrac12\E[(N-h)(N-h+1)]\le\mu^2 .
\end{equation}
\end{lemma}
\begin{proof}
Adjoin two incomparable letters $u,v$, putting $u$ above every
member of $L$ and $v$ below every member of $R$, with only the
relations this forces. Let $a_k$ count extensions in which $v$ is
exactly $k$ positions after $u$. For $k=j+1$ choose a slot for $u$
in the gap of an old word and pass $j$ old letters before inserting
$v$. There are exactly $(N-j)_+$ choices, so $a_{j+1}$ is $t_j$
times the number of old words. Since $u,v$ are incomparable, the
Kahn--Saks inequality~\cite[Theorem~2.5]{KS} gives
$a_k^2\ge a_{k-1}a_{k+1}$ for $k\ge2$
(see also~\cite[Theorem~9.3]{CP}). This proves log-concavity of $t_j$.

The positive terms form an initial segment. Since $t_h=\mu$ and
$t_{h+1}=\mu-1$, nonincreasing ratios give the first bound. Summing
the geometric series gives the second, since its left side equals
$\sum_{j\ge h}t_j$.
\end{proof}

In $P-i$ take $L=D(i)$ and $R=U(i)$, so $N=N_i$.
The lemma with $h=0$ and Jensen's inequality in~\eqref{ap:mid} give
\begin{equation}\label{ap:rho}
                     (T_i+1)/2\le\rho_i\le T_i .
\end{equation}

\subsection{The pair estimates}
For $x\maj y$ put $g=h_y-h_x$ and $Q=q_x+q_y$.
The two choices of constants in~\eqref{ap:three} will control
consecutive minima and a general antichain, respectively.
Call an incomparable pair \emph{crossing} here if
$D(x)\subsetneq D(y)$ and $U(y)\subsetneq U(x)$.
In all other incomparable cases one of the two letters, the
\emph{outer} one, has both neighbourhoods contained in those of
the other. This follows from nesting and the exchange in
Section~\ref{sec:prelim}. Equality in one neighbourhood is allowed.

\begin{proposition}\label{ap:pair}
For every $x\maj y$ the following estimates hold.
\begin{align}
  g&>2/3,\qquad g>1/3+1/(9q)\qquad(q\in\{q_x,q_y\}),
                                             \label{ap:one}\\
  3g-1+\tfrac32 P_0Q&>H_0,\qquad
  (P_0,H_0)\in\{(4,9/2),(8,31/5)\}.
                                             \label{ap:three}
\end{align}
The bounds~\eqref{ap:one} hold for the two outside edges on
adjoining $h_0=0$, $h_{n+1}=n+1$, using $q$ at the real endpoint.
\end{proposition}

\step{Comparable letters}
If $x<_P y$, then $B_x\le\pos(y)$ and $A_y\ge\pos(x)$.
Thus $g\ge\max(\rho_x,\rho_y)$ by~\eqref{ap:mid}.
At an outside edge the same argument uses the real endpoint.
This proves~\eqref{ap:one} in the applicable
cases since $\rho_i\ge(T_i+1)/2\ge1$. For a comparable pair put
$T=\max(T_x,T_y)$. Since $Q\ge2/T$, the left side of
\eqref{ap:three} is at least
$\tfrac12+\tfrac32 T+3P_0/T\ge\tfrac12+\sqrt{18P_0}>H_0$.

\subsection{Nested windows}
\label{ap:nested}
For an incomparable pair with nested windows, pass to the dual
if needed so the outer letter $o$ precedes the inner $i$ in
majority. This preserves the value of $g$ and both deletion ratios. Erase both. In each remaining word the inner interval of slots has length $a$, the outer $b=\ell+a+r$ with $\ell,r$ extra slots on the two sides.
Write $\E_1,\Var_1$ for expectation and variance in a uniform word
on $P-o$. Each exterior word has weight
proportional to $a$, and $i$ occupies a uniform slot $J$ among
$1,\ldots,a$. The slots for $o$ on either side of $i$ number
$N_-=\ell+J$, $N_+=r+a+1-J$. Put $\beta=q_o$, $m=p(i,o)<1/3$,
$w=g-1/3$. Inserting $o$ before $i$ gives the signed distances
$1,\ldots,N_-$ and inserting it after $i$ gives $-1,\ldots,-N_+$.
Averaging over $P-o$ and dividing by the mean number $1/\beta$
of restorations gives
\[
 \beta\E_1 N_-=1-m,\qquad \beta\E_1 N_+=m,\qquad
 2g=\beta\E_1[N_-(N_-+1)-N_+(N_++1)] .
\]
Every successor of $o$ is above $i$. Thus $N_+$ is the distance
from $i$ to the first successor of $o$. With marker sets
$\{i\},U(o)$ in $P-o$, \eqref{ap:tails} gives $\E_1[N_+(N_++1)]\le2m^2/\beta^2$.
Consequently
\[
 2\beta w\ge (1-m)^2-2m^2+\Var_1(\beta N_-)+\beta(1/3-m).
\]
Since $m<1/3$ we have $(1-m)^2-2m^2>2/9$, giving
\[
                 \beta w>1/9+\tfrac12\Var_1(\beta N_-).
\]
Now $\beta\le m$ since $N_+\ge1$, and $q_i\ge\beta$ since restoring $o$ alone gives $b\ge a$
choices against $a$ for $i$ alone. This proves~\eqref{ap:one}.

To use both endpoints we keep the variance. It has two sources,
the choice of the slot $J$ and the variation of the windows
from word to word. Set
\[
 \begin{gathered}
 X=\beta a,\quad V=\beta(\ell+a/2),\quad z=\E_1 X,\quad
 d=\E_1 V=1-m-\beta/2>1/2,\\
 v=z+2\sqrt{\Var_1 X\Var_1 V}.
 \end{gathered}
\]
As $N_+\ge a+1-J$ we have $z\le2m-\beta<2/3-\beta$.
Given the exterior word, the mean of $\beta N_-$ is $V+\beta/2$
and $J$ has variance $(a^2-1)/12$. Total variance gives the first
inequality below. For the second use $\beta\le2/3-z$ in the
difference of squares and apply AM--GM to the two variance terms.
\[
 \beta w>\tfrac19+\tfrac{z^2-\beta^2}{24}
       +\tfrac1{24}\Var_1 X+\tfrac12\Var_1 V
 \ge\tfrac5{54}+\tfrac v{18}.
\]
On the other hand $\E_1(VX)\le dz+\sqrt{\Var_1 X\Var_1 V}\le dv$.
The ratio $q_i/\beta$ is the sum of $b$ over exterior words divided
by the sum of $a$. Recall that the exterior weights under $\E_1$
are proportional to $a$. Therefore by Cauchy--Schwarz,
\[
 \frac{q_i}{\beta}=\E_1(b/a)\ge\tfrac12+\E_1(V/X)
 \ge\tfrac12+\frac{d^2}{\E_1(VX)}\ge\tfrac12+\frac1{2v}.
\]
The same $v$ measures the gain in the first estimate and the loss
in the second. Multiplying and using AM--GM,
\[
 wQ>\left(\tfrac5{54}+\tfrac v{18}\right)
       \left(\tfrac32+\tfrac1{2v}\right)
 \ge\frac{(\sqrt5+1)^2}{36}>\frac9{32}.
\]
Hence $3w+\tfrac32 P_0Q\ge\sqrt{18P_0wQ}>H_0$ in both cases.

\subsection{Crossing windows}

Take a crossing pair $x\maj y$ and erase both letters. In each exterior word their
slot intervals have sizes $a,b$ and overlap in $r\ge1$ slots.
Indeed their representing intervals intersect, so every predecessor
of either is below every successor of either. The two ends of the
slot interval of $x$ weakly precede the corresponding ends for $y$.

The overlap controls how often the comparison reverses. Put
$s=(a+b)/2-r$, $\Pi=ab$, $X=\Pi-r^2$ and $A(r)=r(r+1)/2$.
Each exterior word gives $\Pi+r$ restorations since a shared slot
allows both orders. A reversal requires both slots in the
overlap, with the slot for $y$ weakly earlier than that for $x$.
There are $\binom r2+r=A(r)$ such restorations. Thus $X$ is the
excess of forward over reverse restorations. Over the $\Pi$ pairs
of slots the mean signed slot difference is $s$, the difference
of the midpoints. Passing from slots to positions adds $+1$ to the difference when
$x$ precedes $y$ and $-1$ otherwise. Shared slots contribute zero
in total, as the two orders cancel.

Use $\E_0$ for uniform expectation on $P-\{x,y\}$, before
weighting by the number of restorations. Write
\[
 \begin{gathered}
 K=\E_0 X,\quad \bar A=\E_0 A(r),\quad Z=K+2\bar A=\E_0(\Pi+r),\\
 R=\E_0 r,\qquad m=p(y,x)=\bar A/Z,\qquad u=K/Z=1-2m .
 \end{gathered}
\]
Summing the differences, and restoring just one letter for each
deletion ratio, gives
\begin{equation}\label{ap:cross}
 g=u+\E_0(\Pi s)/Z,\qquad Q=2\E_0(r+s)/Z,\qquad
 \min(q_x,q_y)\ge\E_0\min(a,b)/Z .
\end{equation}
We will use two facts about the common slots,
\begin{equation}\label{ap:overlap}
 K>\bar A,\qquad \bar A\le R^2.
\end{equation}
The first is just $m<1/3$. The second follows from~\eqref{ap:tails}
since $r$ is the distance from the last $D(y)$ to the first $U(x)$.

\step{One endpoint}
For the next calculation sort the lengths anew in each word so
$a\ge b$, and write $e=b-r$. The expressions $\Pi,s,X$ are unchanged.
Then $2bs=X+e^2$, so $\Pi s=a(X+e^2)/2\ge X$ since $a\ge2$ when
$X>0$. Thus $g\ge2u>2/3$.

To compare the mean gap with the shorter length, we claim that
\[
         \Pi s\cdot \Gamma\ge X^2,\qquad \Gamma=\min(2b,\sqrt X+e).
\]
For $2b$ this follows from $\Pi\ge X$. For the other bound put
$v=\sqrt{X+e^2}$. By AM--GM,
\[
 a=b-2e+v^2/b\ge2(v-e),\qquad \Pi s\ge v^2(v-e).
\]
Now $v^2(\sqrt X+e)\ge X(v+e)$ since $v\ge\sqrt X$, and
$(v-e)(v+e)=X$. This proves the claim.

Averaging $X\le\sqrt{\Pi s}\sqrt \Gamma$ and applying Cauchy--Schwarz
gives $\E_0(\Pi s)\E_0 \Gamma\ge K^2$. We have $0<m<u$ and
$\E_0 \Gamma>0$ since $K>\bar A>0$. Besides $\E_0 \Gamma\le2\E_0 b$,
we have $\sqrt K=\sqrt{u/m}\sqrt{\bar A}\le\sqrt{u/m}\,R$
by~\eqref{ap:overlap}. Thus
\[
 \E_0 \Gamma\le\sqrt K+\E_0 e
         \le\sqrt{u/m}\,R+\E_0 e\le\sqrt{u/m}\,\E_0 b .
\]
Combining these two bounds with~\eqref{ap:cross} gives
\[
 (g-u)\min(q_x,q_y)\ge\frac{K^2}{Z^2}\frac{\E_0b}{\E_0\Gamma}
       \ge\max\{u^2/2,\sqrt{u^3m}\}\ge1/9 .
\]
For $u\ge1/2$ use the first term. For $1/3<u\le1/2$ use the
second, since $u^3(1-u)/2$ increases on this interval.
This proves~\eqref{ap:one}.

\step{Both endpoints}
For fixed $r,s$ the product $\Pi$ is largest when the two lengths
are as equal as possible. To exploit this we set aside a positive
multiple of $K-\bar A$. Write $H=H_0$ and for a parameter $k$ put
\[
 W_k=kX-(\Pi+P_0)s=(k-s)\Pi-kr^2-P_0s .
\]
By~\eqref{ap:cross},
\[
 Z(3g-1+\tfrac32 P_0Q-H)
 =(2+3k-H)(K-\bar A)+3\E_0[P_0r-W_k-(H-k)A(r)] .
\]
We take $2+3k>H$. By~\eqref{ap:overlap} it suffices to show
\begin{equation}\label{ap:both}
                  \E_0[W_k+(H-k)A(r)]\le P_0R .
\end{equation}

For large mean overlap, take $k=H$. If $s>H$ then $W_H<0$.
Otherwise $\Pi\le(r+s)^2$ gives
\[
 W_H\le(H^2-P_0)s-Hs^2-s(s+r-H)^2.
\]
For $P_0=8$ this is at most $(H^2-P_0)^2/(4H)<40$. For $P_0=4$
the first two terms sum to at most $14$ on the half-integers
except at $s=3/2,2$. At $3/2$ the product bound loses at least
$1/4$ by parity, lowering the estimate by $(H-s)/4=3/4$.
At $2$ the final square lowers it by at least $1/2$ since $r$ is
integral. Thus $W_H\le14$ in this case. This proves~\eqref{ap:both}
for $R\ge R_*$ with the thresholds below.

For $R\le R_*$, reduce $k$ to improve the bound when the overlap
is small. The price $(H-k)A(r)$ is quadratic in the overlap.
We need only compare its tail with a geometric series.
The table lists the parameters and upper bounds $U_r$ for $BW_k$.
Here $B$ is a scale factor, $h=B(H-k)$ and $\gamma=1-1/R_*$.
\[
\begin{array}{ccccccc|l}
 P_0&H&R_*& k&B&h&\gamma & U_1,U_2,\ldots\\ \hline
 4&9/2&7/2&29/8&8&7&5/7&25,41,43,29,9,0,\ldots\\
 8&31/5&5&5&5&6&4/5&34,60,70,65,55,40,20,0,\ldots
\end{array}
\]
All omitted entries are zero. To verify the bounds, let $l=2s$ be the number of unshared
slots. If $s>k$ we have $W_k<0$. Otherwise replacing $\Pi$ by
$(r+\lfloor l/2\rfloor)(r+\lceil l/2\rceil)$ gives an upper
bound, attained by splitting the unshared slots evenly up to parity.
For this expression twice the decrease from $l$ to $l+1$ is
\[
 (r+\lceil l/2\rceil)(r+\lfloor3l/2\rfloor+1-2k)+P_0.
\]
This is positive for $l\ge4$. At $l=4,5$ it is minimized at $r=1$
and positive there, and for $l\ge6$ both factors are positive.
For $l=0,1,2,3$ subtract $P_0$ from the displayed difference to get,
respectively,
\[
 r(r+1-2k),\quad(r+1)(r+2-2k),\quad
 (r+1)(r+4-2k),\quad(r+2)(r+5-2k).
\]
Hence a maximizing $l$ as $r$ increases from one is $3,2,2,2,1$
in the first row and $4,4,4,3,2,2,1$ in the second, then zero
(choosing zero at the tie $r=8$ in the second row).
Substitution gives $U_r$, rounding the first and seventh entries
of the second row up by $4$ and $5$ for the sign pattern below.

\step{Why a geometric overlap suffices}
Let $F(r)=U_r+hA(r)-BP_0r$, with $U_0=0$. We have $F(0)=F(1)=0$.
The second differences $c_i=U_{i+1}-2U_i+U_{i-1}+h$ for $i\ge1$
start with $-2,-7,-9$ and $-2,-10,-9$ in the two rows and are
nonnegative thereafter, as read directly from the table.

Let $G$ be geometric on $1,2,\ldots$ with
$\pr{G=i}=(1-\gamma)\gamma^{i-1}$. Its mean is $R_*$ and
$\E(G-i)_+=R_*\gamma^i$. We claim that $\E F(G)\le0$ implies
$\E_0 F(r)\le0$. Indeed summing second differences twice gives
$F(r)=\sum_{i\ge1}c_i(r-i)_+$.
By~\eqref{ap:tails} and $R\le R_*$, the numbers $t_i=\E_0(r-i)_+$
satisfy $t_{i+1}\le(1-1/R)t_i\le \gamma t_i$. Thus $t_i/(R_*\gamma^i)$
is nonincreasing. Replace each ratio by its value at $i=3$.
This can only increase a term with $i\le3$, since its coefficient
is negative, and can only increase a term with $i>3$, since its
coefficient is nonnegative. We obtain
\[
 \E_0 F(r)=\sum_{i\ge1}c_it_i
      \le \frac{t_3}{R_*\gamma^3}\E F(G).
\]
Finally $\E A(G)=R_*^2$, so the geometric test is simply
\[
 \sum_{r\ge1} U_r \gamma^{r-1} \le (BP_0-hR_*)R_*^2 .
\]
Evaluate from the last coefficient back to the first. Multiplying
by $\gamma$, adding the next coefficient and rounding up gives
\[
 \begin{array}{rll}
 \gamma=5/7:&9,\ 36,\ 69,\ 91,\ 90 &<735/8,\\
 \gamma=4/5:&20,\ 56,\ 100,\ 145,\ 186,\ 209,\ 202 &<250 .
 \end{array}
\]
Comparing the final entries gives the test. Hence
$\E_0 F(r)\le0$, which gives~\eqref{ap:both} since $BW_k\le U_r$.
This finishes Proposition~\ref{ap:pair}.\hfill$\square$

\section{Minima at the ends of a segment}\label{app:ends}

A small deletion ratio forces space on both sides of a letter.
How many letters with small ratios can fit in a segment? We work directly
with the deletion ratios. On each edge between consecutive majority
labels $i,j$ write the largest of the following weights,
\begin{equation}\label{ap:weights}
  \frac23,\qquad \frac13+\frac{T_i}9,\qquad
  \frac13+\frac{T_j}9,\qquad
  \frac{11}6-2(q_i+q_j),\qquad \frac{12}5-4(q_i+q_j).
\end{equation}
Omit terms involving a marker. Call these the \emph{ordinary}
edge weights. If two comparable real letters lie one or two edges
apart, we may replace the ordinary weights on that whole step by
the single number $(1+T_i)/2$ for either endpoint $i$. A \emph{weighting}
of a segment chooses ordinary edges and such steps that together cover every
edge exactly once. Its weight is the total. Proposition~\ref{ap:pair} bounds
each ordinary edge weight by its mean gap. For the replacement,
use~\eqref{ap:mid} and~\eqref{ap:rho}. Thus the total weight is at
most the difference of the two endpoint means.

The excess of the mean span over the length of $[a,b]$ is
$(h_b-b)-(h_a-a)$. This connects the argument to the displacement
estimates in~\cite[Appendix~B]{ABCH}. Here we choose segments from
suffix minima and their deletion ratios. We shall prove that
every weighting of a segment of $d$ edges has weight less than $d+5/2$. Whenever a segment expands in an extension, some letters must
enter it from outside. The suffix test below gives two alternatives. Either
we can extend the segment at no loss in weight relative to length,
or nesting restricts the expected number of letters that can enter
from that end.

\begin{lemma}[Mass of an antichain]\label{ap:mass}
For an antichain $M$ put $X=\bigcup_{i\in M}D(i)$ and
$Y=\bigcup_{i\in M}U(i)$. Let $K$ count the letters strictly
between the last $X$ and the first $Y$, using markers at missing
ends. Then $\sum_{i\in M} q_i\le\pr{K>0}\le1$.
\end{lemma}
\begin{proof}
The intervals of $M$ have a common point, so every member of $X$ lies below every member of $Y$.
For $i\in M$, insert $i$ in a word on $P-i$ immediately after
completion of $X$. This is legal and the first letter of the gap
identifies $i$. The resulting words are distinct.
\end{proof}

\begin{lemma}[Suffix test]\label{ap:stop}
Start at a real label $a$ and consider the suffix from $a$ onwards.
Choose $x=a+J$ with largest successor set there. Given $x$ and the
minima of the suffix, their indices and their deletion ratios, one
can either exhibit a weighting of some segment $[a,b]$, $b>a$, of weight at least
$b-a$, or conclude that
\begin{equation}\label{ap:entry}
               J/3+\sum_{x\maj y}p(y,x)<5/4 .
\end{equation}
Here $b$ may be the final marker.
\end{lemma}
\begin{proof}
Every nonminimal suffix letter is above $x$, since it is above a
suffix letter whose successor set is contained in $U(x)$. Thus $x$
is among the initial consecutive minima. Write $t$ for the length
of that initial run. List the remaining minima $y_1,\ldots,y_m$ in
majority order, with masses $u_j=q_{y_j}$ and $\sigma=\sum_j u_j$.
Among suffix letters only minima can enter before $x$. The $t-1-J$ initial minima after
$x$ each contribute less than $1/3$, so it suffices to bound
$(t-1)/3+\sum_j p(y_j,x)$ by a number below $5/4$.

\step{The initial run}
If $q_a\le1/6$ or, for $t\ge2$, $q_{a+1}\le1/6$, take $b=a+1$
by~\eqref{ap:weights}. Otherwise put $z=a+t-1$ and $q=q_z$.
For $t\ge3$ let $W$ be the sum of the weights on the $t-1$
internal edges. Use the fourth term of~\eqref{ap:weights}. Each internal mass is counted twice, the
two end masses once. By Lemma~\ref{ap:mass} the initial mass is
at most $1-\sigma$. Since $q_a>1/6$,
\[
 W>(t-1)+\tfrac56(t-1)-4(1-\sigma)+\tfrac13+2q .
\]
If $t\ge5$ and $q\ge1/6$ this already gives $b=z$.
If $t\ge5$ and $q<1/6$, take $b=z+1$, since the next edge
has weight at least $1/3+1/(9q)$ and $2q+1/(9q)\ge1$ on that range.

Now $t\le4$. If $m=0$, then $(t-1)/3\le1$ suffices. Otherwise $x$ lies below the letter at $a+t$.
For $t=1$ take $b=a+1$, since $q_x\le1-\sigma<1$ by Lemma~\ref{ap:mass} and
the comparable step has weight $(1+1/q_x)/2>1$.
For $t=2,3,4$ we can give the first $t$ edges total weight $W'$ satisfying
\begin{equation}\label{ap:initial}
 W'>t-\delta,\qquad
 \delta=\begin{cases}
 \tfrac92(1/2-\sigma)&t=2,\\
 4(1-\sigma)-\tfrac56(t-1)-\tfrac35&t=3,4 .
 \end{cases}
\end{equation}
For $t=2$ use the comparable step from $x$ to $a+t$. If $x=a+1$,
keep the ordinary edge from $a$ to $x$. The other initial minimum
has mass above $1/6$, so $q_x<5/6-\sigma$. Using
$1/q_x\ge6-9q_x$ gives
\[
             W'\ge(1+1/q_x)/2>-\tfrac14+\tfrac92 \sigma=2-\delta .
\]
For $t=3,4$ add the next edge weight to $W$ and use
$2q+1/(9q)\ge2\sqrt2/3>1/3+3/5$.
If $\delta\le0$ take $b=a+t$. We may now assume $\delta>0$,
which gives $\sigma<1/2$ for $t=2$ and the stronger bounds
$\sigma<13/30,9/40$ for $t=3,4$, respectively.

\step{Using both edges at a skipped minimum}
Let $s_j$ count the nonminimal suffix letters before $y_j$ in
majority. For each such $w$, we have $x<_P w$. Since
$x\in D(w)\setminus D(y_j)$, nesting gives $D(y_j)\subsetneq D(w)$.
Also $U(y_j)\subseteq U(w)$, since the opposite inclusion would
force $y_j\maj w$ by exchange. Hence in a word without $y_j$
the slots just before these $s_j$ letters are legal and follow $x$.

List these $s_j$ letters in their actual extension order. Inserting
in any of the first $l$ indicated slots puts $y_j$ before the $l$th
letter. There are
also all the legal slots for $y_j$ before $x$, disjoint from these
and counted once for each $w$. Sum over erased words and divide by
$e(P)$ to obtain
\[
 s_j p(y_j,x)+\tfrac12s_j(s_j+1)u_j\le\sum_w p(y_j,w)<s_j/3.
\]
Thus $p(y_j,x)<1/3-(s_j+1)u_j/2$ since $s_j>0$.

If for any $j$ we have
\[
 s_j+j+3\delta\le
 \sum_{l<j}\left(\frac1{3u_l}-1\right)+\frac2{3u_j}-2 ,
\]
take $b=y_j+1$. To see this, subtract $2/3$ from each unit
edge weight and multiply by three. These contributions are
nonnegative and a minimum of mass $u$ gives at least $1/(3u)-1$
on either incident edge. The path from $a+t$ to $b$ has $s_j+j$
edges. Count the incoming edges at $y_1,\ldots,y_j$ and the outgoing
edge at $y_j$. They are distinct and together contribute at least
the right side. Undoing the rescaling, the weight from $a+t$ to $b$
is at least $s_j+j+\delta$. Now use~\eqref{ap:initial}.
\begin{center}
\begin{tikzpicture}[x=1.06cm,y=.52cm,font=\small]
 \foreach \i/\name in {0/a,1/x,2/z,3/w_1,4/y_1,5/w_2,6/w_3,7/y_2,8/b}
   \node[deep] at (\i,0) {$\name$};
 \foreach \i in {0,1,2,4,7}
   \fill[sea] (\i,.61) circle (1.7pt);
 \foreach \i in {0,1,2,4,5}
   \draw[deep!38,->] (\i+.27,0)--(\i+.73,0);
 \foreach \i in {3,6,7}
   \draw[rust,very thick,->] (\i+.27,0)--(\i+.73,0);
 \draw[sea,thick] (0,-.55)--(0,-.8)--(3,-.8)--(3,-.55);
 \node[below,sea] at (1.5,-.82) {$t$ edges};
 \draw[deep,thick] (3,-.55)--(3,-.8)--(8,-.8)--(8,-.55);
 \node[below,deep] at (5.5,-.82) {$s_2+2$ edges};
 \node[anchor=west,text width=3.7cm,align=left] at (8.65,-.35)
 {Dots mark minima. For $j=2$ count the two incoming arrows and the arrow leaving $y_2$.};
\end{tikzpicture}
\end{center}

Otherwise the strict reverse inequality holds for every $j$.
It gives a lower bound on $s_j$. Substituting in
$6p(y_j,x)<2-3(s_j+1)u_j$ cancels the constant $2$ precisely
because we counted both edges at $y_j$. The result is
\[
 6p(y_j,x)<u_j\left(6+9\delta+\sum_{l<j}(6-1/u_l)\right).
\]
Put $c_l=(6-1/u_l)_+$. The sum of all positive corrections on
the right is at most $\sum_l c_l\sum_{j>l}u_j$.
If $c_l>0$, then $u_l>1/6$. Use the original slot bound
$6p(y_l,x)<2-6u_l$ at that index, since $s_l\ge1$.
This saves at least $12u_l-2=2u_l c_l$ relative to
$(6+9\delta)u_l$. For each such $l$ the total extra contribution at later minima is at most
\[
 c_l\sum_{j>l}u_j\le c_l(\sigma-u_l)\le c_l(1/2-u_l)\le 2u_l c_l .
\]
Thus the saving at $l$ covers all occurrences of $c_l$. Use the
original slot bound at indices with $c_l>0$ and the substituted bound
at the rest. Summing gives
\begin{equation}\label{ap:cancel}
            6\sum_j p(y_j,x)<(6+9\delta)\sigma .
\end{equation}
Finally, by AM--GM,
\[
 \sum_j p(y_j,x)<(1+3\delta/2)\sigma
 \le\tfrac32(\sigma+\delta/4+1/6)^2 .
\]
For $t=2,3,4$ the parenthesis is at most $3/4,3/5,2/5$,
respectively, by~\eqref{ap:initial}. Adding $(t-1)/3$ gives upper
bounds $113/96,181/150,31/25$, all less than $5/4$.
This proves~\eqref{ap:entry}.
\end{proof}

\begin{corollary}\label{ap:path}
Every weighting of a segment of $d$ majority edges, including
possible end markers, has total weight less than $d+5/2$.
In particular $T_i<18$.
\end{corollary}
\begin{proof}
A segment of length zero needs no proof. Otherwise apply the
suffix test at the right endpoint. Whenever it supplies a block,
append it with its weighting and repeat. Stop if the test gives~\eqref{ap:entry}
or if we reach the final marker. Do the same at the left end by
duality. The procedure terminates since every move adds at least
one edge. Each added block has weight at least its length, so it
suffices to bound the enlarged weighting, say on $[a,b]$.

Let $x=b+J$ be the letter given by the test on the right and
$w=a-I$ its counterpart on the left. At a marker use the marker
itself, with zero offset and no reversals. Put
$A=\sum_{y\maj w}p(w,y)$ and $B=\sum_{x\maj y}p(y,x)$.
In a random extension, $(\pos(x)-\pos(w))_+$ is at most $x-w$
plus the number of letters from outside $[w,x]$ that occur between
$w$ and $x$ in that order. Each requires a reversal counted by
$A$ or $B$. Thus the weight on $[a,b]$ is bounded by
\[
 h_b-h_a\le h_x-h_w-\tfrac23(I+J)
 \le b-a+(I/3+A)+(J/3+B)< b-a+5/2
\]
by~\eqref{ap:one} and~\eqref{ap:entry}.
The two ordinary edges at any real letter $i$ have combined weight at least
$2/3+2T_i/9$ and less than $2+5/2$. Thus $T_i<69/4<18$,
proving Proposition~\ref{prop:cut}(1).
\end{proof}

\section{The width bound}\label{app:cut}

The width estimate comes from counting the letters skipped by an
antichain in two ways, through the slots at its ends and through
the length of the intervening segment.

\begin{proof}[Proof of Proposition~\ref{prop:cut}(2)]
Suppose a maximal antichain $M$ has size $k\ge9$. Let $a,b$ be its
first and last indices in majority order, $s=\sum_{i\in M}q_i\le1$.
Use $X,Y,K$ from Lemma~\ref{ap:mass}, so $\E K\ge\pr{K>0}\ge s$.
By maximality every letter skipped between $a$ and $b$ belongs to
$X$ or $Y$. Write $\ell,r$ for their respective numbers and put
$d_*=b-a=k-1+\ell+r$. For an edge of weight $w$ in~\eqref{ap:weights}
write its cost as $C=3w-2\ge0$ and let $\mathcal C$ be the total on this path.
Thus $C\ge T_i/3-1$ at either real endpoint, and on any $d$ edges
in succession the sum is less than $d+15/2$ by Corollary~\ref{ap:path}.

\step{Two measurements of the same path}
If $z$ is one of the $\ell$ skipped predecessors, then
$U(a)\subseteq U(z)$ since every member of $X$ lies below every member of $Y$. Hence $D(a)\subsetneq D(z)$ by
exchange. All $\ell$ therefore lie between the markers of $a$ in
every word without $a$. Inserting just after the $j$th of them
in their actual order gives $j$ reversals among these $\ell$ letters. Thus $N_a\ge\ell+1$ and
\[
 \ell/3>\sum_z p(z,a)\ge\tfrac12\ell(\ell+1)q_a
 \qquad(\ell>0).
\]
Apply~\eqref{ap:tails} with $N=N_a$, $h=\ell$ and $\mu=T_a-\ell$.
Since $N_a(N_a+1)=(N_a-\ell)(N_a-\ell+1)+2\ell N_a-\ell(\ell-1)$,
\eqref{ap:mid} gives
\[
 \rho_a\le T_a-\ell+\frac{\ell(\ell+1)}{2T_a}
                    \le T_a-2\ell/3 ,
\]
using the reversal count when $\ell>0$.
Dually $\rho_b\le T_b-2r/3$. Write $T=T_a+T_b$.
In every extension $B_a$ is at least the position of the first $Y$
and $A_b$ at most the position of the last $X$, with the marker
convention. Thus $\E(B_a-A_b)\ge1+\E K\ge1+s$. Subtracting
the midpoint identities~\eqref{ap:mid} gives
\[
 \mathcal C\le 3(h_b-h_a)-2d_*
       \le 3T-2(\ell+r)-3-3s-2d_*.
\]
For a second bound include the two edges just outside $[a,b]$ in
Corollary~\ref{ap:path}, then subtract their individual bounds
$C\ge T_i/3-1$. This gives
$\mathcal C<d_*+23/2-T/3$. Each skip contributes $-4$ in the first
bound and $1$ in the second. Adding four copies of the second to the
first cancels all skips. In detail,
\[
        5\mathcal C<\tfrac53 T+2(k-1)+43-3s .
\]
Divide by five and use $43/5+(117/5)s\le32$ to obtain
\begin{equation}\label{eq:bothways}
 \mathcal C+24s-T/3 < \tfrac25(k-1)+32 .
\end{equation}

\step{Counting the links}
Call the path joining two successive members of $M$ a link.
Charge each link $12q_i$ at each end, counting the charges at
$a,b$ twice. This distributes the $24s$ in~\eqref{eq:bothways}.
A single edge costs at least $26/5$ with its two ordinary charges
by~\eqref{ap:weights}. A longer link costs at least six, since its
end edges are distinct and each with one charge costs at least
$T_i/3-1+12/T_i\ge3$. All intervening costs are nonnegative.

If every link is a single edge, include the two outside edges and
give them the spare charges at $a,b$. Each then costs at least three. Corollary~\ref{ap:path} gives
$(26/5)(k-1)+6<k+1+15/2+24$, impossible for $k\ge9$.

Otherwise consider the first link, subtracting $T_a/3$ as in
\eqref{eq:bothways}. If it is a single edge from $a$ to $j$, its
charged cost after subtraction is at least $24q_a+12q_j-1$.
The three consecutive edges touching $a$ or $j$ have total cost
less than $3+15/2$. Apply~\eqref{ap:weights} at $a$ twice and $j$ once.
Thus $2T_a+T_j<81/2$, so
\[
 (24q_a+12q_j)(2T_a+T_j)\ge108,\qquad
 24q_a+12q_j-1>5/3 .
\]
If the first link is longer, its end edges alone give at least
$-1+24q_a+3>5/3+4/5$, since $q_a>1/18$.
The last link is symmetric. Thus every long link earns at least
$4/5$ extra, including the two end links if long. Consequently
\[
 \mathcal C+24s-T/3>
 \tfrac{26}5(k-3)+\tfrac{10}3+\tfrac45
 \ge \tfrac25(k-1)+32 ,
\]
contradicting~\eqref{eq:bothways}. For the last comparison the
difference is $2/15$ at $k=9$, and it increases by $24/5$ for
each additional letter.
\end{proof}

\section*{Acknowledgement}
The author acknowledges and thanks Dr.~Imed Zaguia for his support and collaboration.

\section*{Provenance and use of AI}
This paper is the culmination of working through an exhaustive
computer-assisted proof to an analytic one. The analytic proof given here
is fully AI-assisted and uses no numerical certificate.
ChatGPT (including OpenAI Codex) and Claude were used throughout to develop and
check the proofs, to carry out algebra and computations, to write the Lean
formalization, to search the literature, and to draft and edit the text.
The result was produced by these tools, and the author claims no personal
credit for it. The author takes responsibility for the content and plans to
prepare a human-readable version of the proof.

The timeline below lists the earlier results that led to this proof. They were
also produced with AI tools. They have not been made public, and nothing in this
paper depends on them. Here $w$ is the width of a finite interval order other
than a chain, and each entry states that the orders described have a balanced
pair. We write $\mathrm{IO}\{a,b\}$ for the orders represented by closed
intervals with lengths in $\{a,b\}$, so that $\mathrm{IO}\{0,1\}$ consists of the
point--unit orders. An order is $(k+1)$-free if no element is incomparable to
every member of a $k$-element chain.

\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}r@{\hspace{1.6em}}l@{\hspace{1.6em}}l@{}}
\toprule
Date (2026) & Proof & Interval orders covered\\
\midrule
9 November & analytic & $w=3$\\
10 November & computer-assisted & $w=4$\\
11 November & analytic & $w>1035$\\
12 November & computer-assisted & $w>336$\\
13 November & computer-assisted & $w>167$\\
21 November & computer-assisted & $4<w<9$; \ $\mathrm{IO}\{0,1\}$ with $w>22$\\
26 November & computer-assisted & $\mathrm{IO}\{0,1\}$ with $w=9$ or $w>14$\\
27 November & computer-assisted & $\mathrm{IO}\{0,1\}$\\
28 November & computer-assisted & $w>27$\\
29 November & computer-assisted & $w>17$\\
30 November & analytic & $w>43$\\
1 December & computer-assisted & $w<10$ or $w>16$\\
2 December & computer-assisted & $\mathrm{IO}\{1,2\}$\\
5 December & computer-assisted & $(4+1)$-free; \ $w>13$\\
6 December & computer-assisted & $(5+1)$-free\\
10 December & computer-assisted & all\\
\bottomrule
\end{tabular}
\end{center}

\noindent The analytic proof in this paper was developed after the last entry.
The timeline is given for provenance only and is not a claim of priority.

\clearpage
\phantomsection

\end{document}